\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[final,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Separating a random binary word from every rival},
  pdfauthor={Fereydoun Memarzanjany},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\A}{\mathcal{A}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\Dinf}{D_{\infty}}
\newcommand{\Deq}{D_{=}}
\newcommand{\Dle}{D_{\le}}
\newcommand{\Dplus}{D_{+}}

\DeclareMathOperator{\sep}{sep}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\lcp}{lcp}
\DeclareMathOperator{\supp}{supp}

\title[Separating a random binary word]{Separating a random binary word from every rival}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}
\subjclass[2020]{Primary 68Q45, 68R15; Secondary 60C05, 60J10}
\keywords{separating words problem, deterministic finite automata, random words, half-adversarial separation, prefix-labelled pattern matching, Markov chains, transformation semigroups}
\begin{document}

\begin{abstract}
Let $U_n$ be the first $n$ independent fair bits of an infinite sequence. For each distinct finite binary rival, choose a complete deterministic finite automaton accepting exactly one word of the pair. Let $D_n$ be the maximum, over rivals, of the minimum number of states. We prove $D_n/\log_2 n\to1$ almost surely and in mean. For fixed $a>1$, the probability of exceeding $a\log_2 n$ is $n^{1-a+o(1)}$. Restricting rivals to positive length gaps at most $B_n$ makes this probability zero below the budget $\mathrm{lcm}(1,\ldots,\lfloor a\log_2 n\rfloor)$ and preserves the exponent at or above it. These laws extend at scale $\log_{1/\rho} n$ to finite irreducible Markov chains whose maximum cycle geometric mean $\rho<1$ occurs on a self-loop. For equal-length binary rivals we obtain a high-probability lower bound $(1-o(1))\ln n/\ln\ln n$, leaving the typical order unresolved.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A reader with a fixed number of memory states scans a word from left to right. Given two words, how many states suffice to give different answers? Draw the first word at random. An adversary sees it and chooses any other finite word, however long. We design the reader after seeing both words. How much memory can a typical first word force us to use?

Goral\v{c}\'{\i}k and Koubek \cite[pp.~116, 122]{GK1986} credit Choffrut with the worst-case question for two words of length at most $n$ and outline a sublinear upper bound. The reader is a complete deterministic finite automaton (DFA). No DFA on at most $k$ states separates $u,v$ precisely when the two words act identically for \emph{every} substitution of transformations of a $k$-element set for the letters \cite[Fact~1, p.~2]{BKSS2017}. Indeed, differing transformations differ at some possible initial state, and a final set can distinguish the two endpoints. Unused states can be added to any smaller machine.

For equal-length binary pairs the worst-case upper bounds include Robson's $O(n^{2/5}(\log n)^{3/5})$ \cite[Theorem~3, p.~213]{Robson1989}, Chase's $O(n^{1/3}(\log n)^7)$ \cite[preprint, Theorem~1, p.~1]{Chase2021}, and Bathie's $O(n^{1/4}(\log n)^8)$ \cite[Theorem~1, p.~1]{Bathie2026quarter}. Demaine, Eisenstat, Shallit and Wilson \cite[Theorem~6, pp.~150--151]{DESW2011} give a logarithmic lower bound. More recently Howe, Huffman, Kohlmeyer and Kruer \cite[Theorem~1.1, p.~1]{HHKK2026} report a superlogarithmic bound, and Xu and Regan \cite[Theorem~1.1, p.~1]{XR2026} report a lower bound $\exp(c\sqrt{\log n})$ for all sufficiently large $n$. These worst-case estimates provide context only.

For two independent uniform length-$n$ words conditioned to differ, the expected cost is at most four \cite[Proposition~5, proof, p.~150]{DESW2011}. Indeed the first disagreement, numbered from one, has a geometric law with success probability $1-1/|\A|$, conditioned to be at most $n$. Its expectation is at most two and a prefix test uses two extra states. Bathie \cite[Theorem~1.1, p.~2]{Bathie2026half} studies the intermediate, half-adversarial setting of our opening question and states a bound $O((\log n)^{7/3}\operatorname{poly}(\log\log n))$ with failure probability at most $n^{-C}$ for a constant $C$. We discuss the rival quantifiers and the subsequent repairs in Section~\ref{subsec:comparison}.

Two elementary observations already put the typical unrestricted cost between about $\log_2 n$ and $2\log_2 n$. Long constant runs admit hard extensions. Distinct short factors give efficient tests, using ingredients already present in Google DeepMind's formalization \cite[\texttt{Random.lean}, lines~496, 683]{GDM2026}. Our main step is to distinguish repeated occurrences cheaply enough to attain the smaller leading constant. We give a bound on mean absolute error, compute the polynomial tail exponent, and determine when a positive length allowance preserves it. The matching lower bound uses longer rivals. Equal-length rivals require a different argument.

\subsection{Definitions and quantifier regimes}\label{subsec:defs}

Throughout the paper, $\A$ denotes a finite alphabet of cardinality $q = |\A| \ge 2$. Write $\A^n$ for the set of words of length $n \ge 0$, $\A^{\le n} = \bigcup_{m=0}^n \A^m$, and $\A^* = \bigcup_{m \ge 0} \A^m$, with $\varepsilon \in \A^0$ the empty word. Index letters from $0$: a word $u \in \A^n$ is written $u = u_0 u_1 \cdots u_{n-1}$, and for $0 \le i \le j \le n$ its factor $u[i,j)$ is $u_i u_{i+1} \cdots u_{j-1}$ of length $j-i$ (so $u[0,i)$ is the prefix of $i$ letters already read before position $i$).

\begin{definition}[Deterministic separation and rival functionals]\label{def:dfa-sep}
A \emph{complete deterministic finite automaton} over $\A$ is a $5$-tuple $M = (Q, \A, \delta, q_0, F)$ consisting of a finite nonempty state set $Q$, a complete transition function $\delta \colon Q \times \A \to Q$, an initial state $q_0 \in Q$, and an accepting subset $F \subseteq Q$. Define the extended transition map $\hat{\delta} \colon Q \times \A^* \to Q$ inductively by $\hat{\delta}(q,\varepsilon) = q$ and $\hat{\delta}(q, xb) = \delta(\hat{\delta}(q,x), b)$ for $x \in \A^*$ and $b \in \A$. The language accepted by $M$ is $L(M) = \{w \in \A^* : \hat{\delta}(q_0,w) \in F\}$.

For distinct words $u, v \in \A^*$, the automaton $M$ \emph{separates} $u$ and $v$ if $|\{u,v\} \cap L(M)| = 1$. Since replacing $F$ by $\{\hat{\delta}(q_0,u)\}$ turns any transition table with $\hat{\delta}(q_0,u) \neq \hat{\delta}(q_0,v)$ into a separator, the pairwise separation cost
\begin{equation}\label{eq:sep-def}
  \sep(u,v) := \min\bigl\{|Q| : M=(Q,\A,\delta,q_0,F) \text{ separates } u \text{ and } v\bigr\}
\end{equation}
satisfies $\sep(u,v) = \sep(v,u) \ge 2$. For any word $u \in \A^n$ with $n \ge 1$, any positive gap $d \ge 1$, and any positive gap budget $B \ge 1$, define
\begin{align}
  \Dinf(u) &:= \max_{v \in \A^* \setminus \{u\}} \sep(u,v), &
  \Deq(u)  &:= \max_{v \in \A^n \setminus \{u\}} \sep(u,v), \label{eq:dinf-deq}\\
  \Dle(u)  &:= \max_{v \in \A^{\le n} \setminus \{u\}} \sep(u,v), &
  E_d(u)   &:= \max_{v \in \A^{n+d}} \sep(u,v), \label{eq:dle-ed}\\
  \Dplus(u;B) &:= \max_{1 \le d \le B} E_d(u), &
  \Dle(u;n+B) &:= \max_{v \in \A^{\le n+B} \setminus \{u\}} \sep(u,v). \label{eq:dplus}
\end{align}
\end{definition}

Because $|\A| \ge 2$ and $n \ge 1$, each rival set in~\eqref{eq:dinf-deq}--\eqref{eq:dplus} is nonempty, and we clearly have $2 \le \Deq(u) \le \Dle(u) \le \Dle(u;n+B) \le \Dinf(u)$ as well as $\Dplus(u;B) \le \Dle(u;n+B) \le \Dinf(u)$. That the supremum $\Dinf(u)$ over the infinite set $\A^* \setminus \{u\}$ is finite---and that the quantifier order $\forall v \neq u\,\exists M_v$ inside $\Dinf(u)$ differs fundamentally from $\exists M\,\forall v \neq u$---is recorded by the following elementary observation, proved in Section~\ref{sec:patterns}.

\begin{proposition}[Universal single-word recognition versus per-rival separation]\label{prop:universal-recognizer}
Let $|\A| \ge 2$ and $u \in \A^n$ with $n \ge 0$. The minimum number of states of a single complete DFA $M$ separating $u$ simultaneously from every $v \in \A^* \setminus \{u\}$ equals $n + 2$. In particular, for $n \ge 1$, $\Dinf(u) \le n + 2$.
\end{proposition}

Thus requiring one fixed DFA prior to seeing the rival forces linear state complexity $n+2$ on \emph{every} word $u \in \A^n$, whereas allowing the DFA to depend on the rival reduces the typical cost for fair binary words to $(1+o(1))\log_2 n$.

\subsection{Main results}\label{subsec:results}

Our probabilistic theorems apply both to uniform binary strings and, more generally, to prefixes of finite-state Markov chains whose maximum cycle geometric mean is realized on a self-loop.

\begin{definition}[Admissible self-loop Markov source]\label{def:markov-source}
An \emph{admissible self-loop Markov source} on a finite alphabet $\A$ ($|\A| \ge 2$) is a time-homogeneous Markov chain $(X_0, X_1, X_2, \dots)$ on $\A$ with transition matrix $P = (P_{xy})_{x,y \in \A}$ and arbitrary initial distribution $\mu$ on $\A$ such that:
\begin{enumerate}
  \item $P$ is irreducible on $\A$; and
  \item if $\rho := \max_{\gamma} \bigl(\prod_{r=0}^{k-1} P_{x_r x_{r+1}}\bigr)^{1/k}$ denotes the maximum geometric mean of transition probabilities over all directed cycles $\gamma = (x_0, x_1, \dots, x_k = x_0)$ ($k \ge 1$) of positive probability, there exists a letter $s \in \A$ such that $P_{ss} = \rho$.
\end{enumerate}
For $n \ge 1$, we write $U_n := X_0 X_1 \cdots X_{n-1} \in \A^n$ for the random prefix of length $n$.
\end{definition}

Under the maximizing self-loop hypothesis, irreducibility on $|\A| \ge 2$ forces $0 < \rho < 1$: every state belongs to a positive-probability cycle, so $\rho > 0$, while $P_{ss} = 1$ would forbid transitions out of $s$ to $\A \setminus \{s\}$. Definition~\ref{def:markov-source} encompasses:
\begin{itemize}
  \item independent fair bits on $\{0,1\}$, with $\rho = 1/2$ and $s \in \{0,1\}$;
  \item independent identically distributed letters on $\A$ of full support $(p_x)_{x \in \A}$, where $\rho = \max_{x \in \A} p_x$ is attained at any most probable letter $s$;
  \item uniformly random freely reduced words of length $n$ in a free group $F_d$ of rank $d \ge 2$: on the signed generator alphabet $\A = \{x_1^{\pm 1}, \dots, x_d^{\pm 1}\}$ of size $2d \ge 4$, take $\mu$ uniform on $\A$ and $P_{xy} = 1/(2d-1)$ for $y \neq x^{-1}$ (with $P_{x,x^{-1}} = 0$), so every positive transition equals $\rho = 1/(2d-1)$ and every generator satisfies $P_{ss} = \rho$.
\end{itemize}

For $n \ge 16$ (so that $\ln\ln\ln n > 0$), define the fluctuation scale
\begin{equation}\label{eq:wn-def}
  w_n := \sqrt{\frac{\ln n\,\ln\ln n}{\ln\ln\ln n}}.
\end{equation}

\begin{theorem}[Sharp law and polynomial tail for unrestricted rivals]\label{thm:main}
Let $(X_0, X_1, \dots)$ be an admissible self-loop Markov source on $\A$ with parameter $\rho \in (0,1)$, and set $\lambda_n := \log_{1/\rho} n = (\ln n)/\ln(1/\rho)$ for $n \ge 1$.
\begin{enumerate}
  \item \emph{(Almost-sure and $L^1$ convergence.)} Along the random trajectory,
  \begin{equation}\label{eq:main-lln}
    \lim_{n \to \infty} \frac{\Dinf(U_n)}{\lambda_n} = 1 \quad \text{almost surely,} \qquad
    \EE\bigl|\Dinf(U_n) - \lambda_n\bigr| = O(w_n).
  \end{equation}
  In particular, $\EE[\Dinf(U_n)]/\lambda_n \to 1$ as $n \to \infty$.
  \item \emph{(Uniform upper tail and power-law exponent.)} There exist constants $C_1 > 0$ and $n_0 \ge 16$, depending only on $P$, such that for all $n \ge n_0$ and all integers $k \ge 1$,
  \begin{equation}\label{eq:uniform-tail}
    \PP\bigl\{\Dinf(U_n) > k\bigr\} \le n \rho^k (k+1) \exp(C_1 w_n).
  \end{equation}
  Paired with the matching lower tail, for every fixed real $a > 1$ one has
  \begin{equation}\label{eq:tail-exponent}
    \PP\bigl\{\Dinf(U_n) > a\lambda_n\bigr\} = n^{1 - a + o(1)} \qquad (n \to \infty).
  \end{equation}
  \item \emph{(Polynomial-confidence threshold.)} For every fixed $C > 0$, the least integer state threshold $k_n(C) := \min\{k \in \ZZ_{\ge 1} : \PP\{\Dinf(U_n) > k\} \le n^{-C}\}$ satisfies
  \begin{equation}\label{eq:poly-confidence}
    (1 + C)\lambda_n - O_C(1) \le k_n(C) \le (1 + C)\lambda_n + O_C(w_n).
  \end{equation}
\end{enumerate}
In the special case of independent fair bits on $\{0,1\}$, equations~\eqref{eq:main-lln}--\eqref{eq:poly-confidence} hold with $\rho = 1/2$ and $\lambda_n = \log_2 n$.
\end{theorem}

Part~(3) highlights a genuine separation of leading constants: whereas $(1 + o(1))\log_2 n$ states suffice almost surely and in expectation for a fair binary word, demanding failure probability at most $n^{-C}$ forces the strictly larger leading constant $(1 + C)\log_2 n$. For uniformly random freely reduced words of rank $d \ge 2$, both the upper bound against all words over $\A^*$ and the lower bound using freely reduced rivals have scale $\log_{2d-1} n$ (see Remark~\ref{rem:reduced-rivals}).

Our second main theorem gives a divisibility test at prescribed gaps under a run hypothesis. It also gives a uniform profile and an exact budget cutoff for the tail exponent. For integers $k \ge 1$, $d \ge 1$, and $B \ge 1$, set
\begin{equation}\label{eq:lcm-j-H}
  \begin{aligned}
    L(k) &:= \lcm(1,2,\dots,k), \\
    j(d) &:= \min\{j \ge 2 : j \nmid d\}, \qquad
    H(B) := \min\{j \ge 2 : L(j) > B\},
  \end{aligned}
\end{equation}
with $L(0):=1$ for the empty least common multiple. For instance, $j(6) = 4$, $j(7) = 2$, $L(4) = 12$, and $H(12) = 5$.

\begin{theorem}[Positive length-gap profile and rare-event cutoff]\label{thm:gap-profile}
Let $|\A| \ge 2$ and $n \ge 1$.
\begin{enumerate}
  \item \emph{(Deterministic divisibility threshold.)} If $u \in \A^n$ contains a run of $t \ge 0$ consecutive copies of a single letter, then simultaneously for all integers $d \ge 1$ and $B \ge 1$,
  \begin{align}
    \min\{t+2, j(d)\} &\le E_d(u) \le \min\{\Dinf(u), j(d)\}, \label{eq:ed-sandwich}\\
    \min\{t+2, H(B)\} &\le \Dplus(u;B) \le \min\{\Dinf(u), H(B)\}. \label{eq:dplus-sandwich}
  \end{align}
  In particular, for every integer $k$ with $1 \le k \le t + 1$, a rival $v \in \A^{n+d}$ ($d \ge 1$) with $\sep(u,v) > k$ exists if and only if $L(k) \mid d$; consequently, the least positive extra length admitting a rival of cost greater than $k$ is $L(k)$, and $\Dplus(u;B) > k$ holds if and only if $B \ge L(k)$.
  \item \emph{(Typical positive-gap law.)} Let $(X_0, X_1, \dots)$ be an admissible self-loop Markov source with parameter $\rho \in (0,1)$ and $\lambda_n = \log_{1/\rho} n$. Then
  \begin{equation}\label{eq:uniform-profile}
    \begin{aligned}
      \EE\Bigl[\sup_{B \ge 1} \bigl|\Dplus(U_n;B) - \min\{H(B), \lambda_n\}\bigr|\Bigr] &= O(w_n),\\
      \sup_{B \ge 1} \frac{\bigl|\Dplus(U_n;B) - \min\{H(B), \lambda_n\}\bigr|}{\lambda_n} &\xrightarrow{\text{a.s.}} 0.
    \end{aligned}
  \end{equation}
  For every fixed $\delta > 0$, $\Dplus(U_n; \lfloor n^\delta \rfloor)/\lambda_n \to \min\{\delta \ln(1/\rho), 1\}$ almost surely and in $L^1$. Moreover, if $0 < \delta < 1/\ln(1/\rho)$, there exists $c_\delta > 0$ such that exact equality $\Dplus(U_n;B) = H(B)$ holds simultaneously for all $1 \le B \le \lfloor n^\delta \rfloor$ outside an event of probability at most $\exp(-n^{c_\delta})$ for all large $n$.
  \item \emph{(Sharp rare-event cutoff.)} Under Definition~\ref{def:markov-source}, fix $a > 1$ and set $k_n := \lfloor a\lambda_n \rfloor$. For every sequence of positive integer budgets $(B_n)_{n \ge 1}$,
  \begin{equation}\label{eq:gap-cutoff}
    \begin{aligned}
      \PP\bigl\{\Dplus(U_n;B_n) > a\lambda_n\bigr\}
      &= \PP\bigl\{\Dplus(U_n;B_n) > k_n\bigr\} \\
      &= \begin{cases}
           0 & \text{if } B_n < L(k_n),\\[2pt]
           n^{1 - a + o(1)} & \text{if } B_n \ge L(k_n),
         \end{cases}
    \end{aligned}
  \end{equation}
  where the zero branch holds deterministically for every $n \ge 1$ satisfying $B_n < L(k_n)$ and the asymptotic branch holds as $n \to \infty$ along every subsequence satisfying $B_n \ge L(k_n)$. In particular, for $B_n = \lfloor n^\delta \rfloor$ ($\delta > 0$), $\PP\{\Dplus(U_n;\lfloor n^\delta \rfloor) > a\lambda_n\}$ is eventually $0$ when $\delta < a/\ln(1/\rho)$ and equals $n^{1-a+o(1)}$ when $\delta > a/\ln(1/\rho)$ (with threshold $a/\ln 2$ for independent fair bits).
\end{enumerate}
\end{theorem}

Prescribing $d$ and allowing $1\le d\le B$ can give very different answers. Any odd gap admits a two-state parity test. With a budget $B$, the choice $d_*=L(H(B)-1)$ maximizes $j(d)$ and guarantees the lower bound in~\eqref{eq:dplus-sandwich}. In particular it realizes $H(B)$ when $H(B)\le t+2$. For larger budgets we use the sandwich without claiming that $d_*$ always maximizes $E_d(u)$.

When no extra length is permitted, unary pumping into a single run alters word length and no longer applies. Instead, counting equivalence classes of accessible rooted transition tables yields a high-probability lower bound of order $\ln n / \ln\ln n$.

\begin{proposition}[Equal-length counting bound]\label{prop:equal-length}
Let $(X_0, X_1, \dots)$ be an admissible self-loop Markov source on $\A$ of alphabet size $q = |\A| \ge 2$ with cycle parameter $\rho \in (0,1)$ and path constant $A = \rho^{-q}$. For every $n \ge 1$ and $k \ge 1$,
\begin{equation}\label{eq:equal-count}
  \PP\bigl\{\Deq(U_n) \le k\bigr\} \le A \rho^n \, k^{\sum_{j=1}^k j^{q j}/(j-1)!},
\end{equation}
where for independent fair bits on $\{0,1\}$ ($q=2$, $\rho=1/2$) one may take $A = 1$. Consequently, for every fixed $0 < \varepsilon < 1$, there exists $c_\varepsilon > 0$ such that for all sufficiently large $n$, with probability at least $1 - \exp(-c_\varepsilon n)$,
\begin{equation}\label{eq:equal-lower}
  \Deq(U_n) > \frac{1 - \varepsilon}{q - 1}\,\frac{\ln n}{\ln\ln n}.
\end{equation}
Combining~\eqref{eq:equal-lower} with Theorem~\ref{thm:main} bounds both $\Deq(U_n)$ and $\Dle(U_n)$ almost surely between $\bigl((1-o(1))/(q-1)\bigr)\ln n/\ln\ln n$ and $(1+o(1))\log_{1/\rho} n$.
\end{proposition}

Whether the true typical order of $\Deq(U_n)$ and $\Dle(U_n)$ for fair binary words is $\Theta(\ln n)$, $\Theta(\ln n/\ln\ln n)$, or intermediate is left unresolved here; Section~\ref{sec:lengths} explains why neither run transfer nor endpoint counting closes this $\Theta(\ln\ln n)$ factor.

\subsection{Comparison with Bathie's theorem and its formalization}\label{subsec:comparison}

Careful comparison of quantifiers clarifies the exact relationship between Theorems~\ref{thm:main}--\ref{thm:gap-profile}, Bathie's preprint \cite{Bathie2026half}, and Google DeepMind's Lean~4 formalization \cite{GDM2026}.

Bathie's introduction \cite[p.~1]{Bathie2026half} bounds both lengths by $n$ in the worst-case problem. His displayed Theorem~1.1 (p.~2) places $\forall v\ne u$ inside the probability over a uniform binary $u$ of length $n$, without an explicit restriction on $|v|$. We use the unrestricted reading of that display. It quantifies $C$ existentially. Lemma~4.3 (p.~8) states its sparsity estimate for every fixed $C>0$. The transducers of \S4.2 have $2k-1$ reachable states and report whether each complete aligned $k$-block equals a chosen $w$. Two issues affect the application in \S4.3. Lemma~4.4 (p.~9) assumes equal lengths, and the sparse-word Lemma~4.2 (p.~6) requires the second word to be no longer than the first.

Google DeepMind \cite[\texttt{Random.lean}, lines~293, 380--409, 789--991, 999--1006, 1073--1088]{GDM2026} handles these issues as follows.
\begin{enumerate}
  \item Even when $|u| = |v| = n$, if $k \nmid n$ and $u, v$ disagree only in the trailing incomplete residue of $n \bmod k$ letters---for example $n = 3$, $k = 2$, $u = 110$, and $v = 111$---every transducer $T_w \in \mathcal{F}_2$ emits only one symbol (for the first two letters $11$) and discards the final bit, yielding $T_w(110) = T_w(111)$ for all $w \in \{0,1\}^2$. The formalization takes $k=\lfloor\log_2 n\rfloor$ in the large-$n$ argument and repairs the $|v| \le n$ regime (\texttt{thm\_main\_le}, line~999) by separating disagreements in the final $n \bmod k < k$ positions directly with a suffix automaton of size at most $k+1$, and separating $|v| < n$ by a prime-modulus length counter of size $O(\log n)$.
  \item For $|v|>n$, an upper bound depending on the larger length gives no uniform guarantee in $n$. To handle $|v| > n$ in the unrestricted theorem (\texttt{thm\_main}, line~1081), DeepMind's \texttt{Random.lean} proves two standalone lemmas: if $u$ has no repeated factor of length $r$, then $\sep(u,v) \le r + 3$ for \emph{every} word $v \neq u$ of arbitrary length (\texttt{sep\_le\_of\_no\_repeated\_factor}, line~496), and the probability of a repeated length-$r$ factor is at most $n^2 2^{-r}$ (\texttt{prob\_repeated\_factor\_le}, line~683).
\end{enumerate}

Both Lean theorems take every real $C>0$ and $n\ge4$, with multiplicative constant and iterated-log exponent chosen before $n$. The proof of the bounded version takes exponent three. The two no-repeat lemmas alone give an $O(\log n)$ upper bound against \emph{all} rivals by taking $r=\lceil(2+C)\log_2 n\rceil$ for large $n$. In fact the prefix, suffix and factor counts already available in \cite[\texttt{Defs.lean}, lines~307, 878, 997]{GDM2026} suffice for $r+2$. We give a sharp version in Corollary~\ref{cor:one-state}.

The no-repeat condition itself has a factor of two in its threshold. For fair bits the $N=\lfloor n/r\rfloor$ disjoint aligned blocks are independent uniform choices among $2^r$ words. If $N>2^r$, a repeat is certain. Otherwise the probability of no repeat among them is
\[
  \prod_{j=0}^{N-1}(1-j2^{-r})\le \exp\bigl(-\tbinom N2 2^{-r}\bigr).
\]
For $r=\lfloor(2-\varepsilon)\log_2 n\rfloor$ and $0<\varepsilon<1$ this tends to zero. For $r=\lfloor(2+C-\varepsilon)\log_2 n\rfloor$, $0<\varepsilon<\min(C,1)$, the probability of some repeat is at least a constant times $n^{-C+\varepsilon}/(\ln n)^2$, exceeding $n^{-C}$ eventually. Together with the union bound these are leading constants for certifying distinctness. They give no lower bound on the separation cost of a word with repeats.

\subsection{Proof outline: removing the factor of two}\label{subsec:outline}

To reduce the typical state cost from $2\log_2 n$ to $\log_2 n$, we allow length-$r$ factors with $r \approx \log_2 n$ to repeat up to $h$ times in $U_n$, provided their starting positions are separated by gaps of at least $G = L(m)^5$ fresh letters ($m \asymp w_n = o(\ln n)$) and each occurrence can be distinguished from the other occurrences of the \emph{same} factor by the state of a small auxiliary automaton read on the prefix preceding it.

Three steps carry out this strategy:
\begin{enumerate}
  \item \emph{Additive-cost prefix-guarded matching (Section~\ref{sec:patterns}).} Pairing a $p$-state prefix labeller $H$ with a pattern position in $\{0,\dots,\ell\}$ gives $p(\ell+1)$ possible pairs. Even this information can lose the label at the start of a match. Lemma~\ref{lem:guard} shows instead that $p + \ell$ states suffice to test either an anywhere occurrence or a terminal suffix occurrence of a pattern $z$ starting from a \emph{prescribed} state $q$ of $H$: while a partial match $z[0,j)$ is active, determinism of $H$ from the known entry state $q$ reconstructs both $H$'s current state and every shorter overlapping eligible candidate on $z[0,j)b$ without storing $H$'s state alongside $j$. Proposition~\ref{prop:isolate} deduces $\Dinf(u) \le r + m + 1$ whenever each length-$r$ occurrence in $u$ is isolated by a single automaton of size at most $m$.
  \item \emph{Multi-prime Fourier mixing across one fresh gap (Section~\ref{sec:mixing}).} For all primes $p \in (m/16, m]$ and multipliers $a \in \FF_p^\times$, we run the $p$-state affine automata $y \mapsto ay + f(x) \bmod p$ on an excursion-indicator digit $f(x)$. Across a single gap of $g \ge L(m)^5$ fresh letters, these $d_m \asymp m^2/\ln m$ coordinates are heavily algebraically dependent. Nevertheless, reducing character phases modulo each prime and inverting $(p-1)\times(p-1)$ Vandermonde systems shows that every nontrivial character on the joint label group $\G = \prod_p \FF_p^{\,p-1}$ moves by an $L(m)$-th root of unity at some periodic offset, and conditioning the Markov chain on $L(m)^4 - 2$ disjoint interior bridges forces every nontrivial Fourier coefficient below $\exp(-c L(m)^2) \ll |\G|^{-1}$, bounding the conditional joint point mass by $2/|\G|$ (Lemma~\ref{lem:mix}).
  \item \emph{Comparison with independent uniform labels before the union bound (Section~\ref{sec:probability}).} Rather than conditioning on the full random occurrence set of a factor, Proposition~\ref{prop:finite-tail} fixes an arbitrary well-spaced tuple of $l+1 \le h$ start indices, multiplies the sequential conditional upper bound $2A\rho^r/|\G|$ across the $l$ gaps, and dominates the collision probability by an independent uniform product law on $\G^l$ \emph{before} summing over tuples of starts. Under the comparison law, coordinates are genuinely independent and each coordinate fails with probability at most $l/p < 16l/m$, contributing $(16h/m)^{d_m} \le n^{-3}$ for $m = \lceil 15 w_n \rceil$ and $h = \lfloor m/\sqrt{\ln m}\rfloor$. Close repeats within distance $r + L(m)^5 = n^{o(1)}$ then govern the leading term, matching the unary run lower bound of Lemma~\ref{lem:unary}.
\end{enumerate}

Section~\ref{sec:methods} details the human and AI contributions and verification scope. Sections~\ref{sec:patterns}--\ref{sec:probability} prove Proposition~\ref{prop:universal-recognizer} and Theorem~\ref{thm:main}, Section~\ref{sec:lengths} proves Theorem~\ref{thm:gap-profile} and Proposition~\ref{prop:equal-length}, and Section~\ref{sec:checks} records the finite computational checks and formalization boundaries.

\section{Methodology}\label{sec:methods}

The following account draws on the research and drafting records.

\subsection{Human direction and AI tool contributions}\label{subsec:attribution}

\begin{itemize}
  \item Early notes credited to OpenAI Astra developed the distinct-factor and unary-run comparison, the $r+2$ count, the disjoint-block estimate, the elementary least-common-multiple bound and the accessible-table argument. Those notes do not specify a model build.
  \item OpenAI Codex with GPT-6.3 Astra developed the occurrence isolation and additive matching proofs, the multi-prime mixing argument, the fixed-tuple comparison, the Markov analysis and the positive-gap bounds. It also carried out literature searches and wrote finite tests. A companion calculation gave the positive-budget cutoff for fair bits.
  \item Google Gemini 4 Carbon drafted the consolidated article, including the explicit prime-window constants, the uniform mean and almost-sure gap estimates and the extension of the cutoff to Markov sources. It checked references and consolidated the computational tests.
  \item OpenAI GPT-6.3 Astra in Codex at maximum reasoning effort reviewed the draft, checked sources, Lean statements and computations, corrected the Fourier calculation, rival lengths and attribution, and added the disjoint-block argument in Section~\ref{subsec:comparison}. A second review by the same model checked the revisions, ran further tests, clarified notation, corrected citations and added the Horner comparison.
\end{itemize}

\subsection{Verification scope, data access, and limitations}\label{subsec:scope-limits}

The proofs in Sections~\ref{sec:patterns}--\ref{sec:lengths} are mathematical arguments independent of computation. Section~\ref{sec:checks} describes supplementary finite tests with Python 3.12.3. These used generated words, tables and transition probabilities only. The scripts and logs are retained privately. No external data set or public code deposit is required to follow the proofs, and no public deposit of the tests is claimed.

No Lean proof of the new estimates is furnished. Google DeepMind's separate Apache-2.0 formalization \cite{GDM2026} of Bathie's CC~BY~4.0 preprint \cite{Bathie2026half} credits Gemini~4. We compare statements in its published source at the commit given in the bibliography. We did not compile these external projects or use them to certify the results of this article.

\section{Universal recognizers and prefix-labelled pattern matching}\label{sec:patterns}

We begin by proving Proposition~\ref{prop:universal-recognizer}, recording basic monotonicity properties under word concatenation, and constructing the additive-state prefix-labelled pattern matchers that underlie our upper bound.

\begin{proof}[Proof of Proposition~\ref{prop:universal-recognizer}]
Let $u = u_0 \cdots u_{n-1} \in \A^n$ ($n \ge 0$). To recognize $\{u\}$ with $n+2$ states, take $Q = \{0, 1, \dots, n, \perp\}$, initial state $0$, accepting set $F = \{n\}$, and transitions $\delta(i, u_i) = i+1$ for $0 \le i < n$, with $\delta(i, c) = \perp$ for $0 \le i < n$ and $c \in \A \setminus \{u_i\}$, and $\delta(n, c) = \delta(\perp, c) = \perp$ for all $c \in \A$. A word reaches state $n$ if and only if it equals $u$, so this $(n+2)$-state complete DFA separates $u$ from every $v \in \A^* \setminus \{u\}$.

Conversely, let $M = (Q, \A, \delta, q_0, F)$ be any complete DFA separating $u$ from every $v \in \A^* \setminus \{u\}$. Replacing $F$ by $Q \setminus F$ if $u \notin L(M)$ preserves $|Q|$ and ensures $L(M) = \{u\}$. Fix a letter $b \in \A$ and consider the $n+2$ words
\[
  w_i := u[0,i) \quad (0 \le i \le n), \qquad w_{n+1} := ub.
\]
We claim that the states $s_i := \hat{\delta}(q_0, w_i)$ ($0 \le i \le n+1$) are pairwise distinct. Indeed, for $0 \le i < j \le n$, appending the suffix $y := u[j,n)$ of length $n-j$ yields $w_j y = u \in L(M)$, whereas $|w_i y| = i + n - j < n$ gives $w_i y \notin L(M)$, so $\hat{\delta}(s_i, y) \neq \hat{\delta}(s_j, y)$ and hence $s_i \neq s_j$. Similarly, for $0 \le i \le n$, appending $y' := u[i,n)$ yields $w_i y' = u \in L(M)$, whereas $|w_{n+1} y'| = n + 1 + (n - i) \ge n + 1$ gives $w_{n+1} y' \notin L(M)$, forcing $s_i \neq s_{n+1}$. Therefore $|Q| \ge n + 2$.
\end{proof}

\begin{lemma}[Monotonicity under right extension]\label{lem:monotone}
For every $u \in \A^n$ ($n \ge 1$), every $x \in \A^*$, and every $d \ge 1$,
\begin{equation}\label{eq:monotone}
  \Dinf(u) \le \Dinf(ux), \qquad \Deq(u) \le \Deq(ux), \qquad E_d(u) \le E_d(ux).
\end{equation}
\end{lemma}

\begin{proof}
Let $v \in \A^* \setminus \{u\}$. Right cancellation in the free monoid $\A^*$ gives $vx \neq ux$, with $|vx| = |ux|$ when $|v| = |u|$ and $|vx| = |ux| + d$ when $|v| = |u| + d$. If a complete DFA $M = (Q, \A, \delta, q_0, F)$ separates $ux$ and $vx$, then $\hat{\delta}(q_0, ux) \neq \hat{\delta}(q_0, vx)$. Since $\hat{\delta}(q_0, wx) = \hat{\delta}(\hat{\delta}(q_0,w), x)$, we must already have $\hat{\delta}(q_0, u) \neq \hat{\delta}(q_0, v)$. Redefining the accepting set of $M$ to be $\{\hat{\delta}(q_0, u)\}$ produces a $|Q|$-state separator for $(u,v)$, so $\sep(u,v) \le \sep(ux,vx)$. Maximizing over the respective rival sets proves~\eqref{eq:monotone}.
\end{proof}

\begin{definition}[Labelling automata, eligible matches, and isolation]\label{def:labelling}
A \emph{labelling automaton} over $\A$ is a deterministic transition system $H = (S, \A, \delta_H, s_0)$ consisting of a finite nonempty state set $S$, a complete transition function $\delta_H \colon S \times \A \to S$, and an initial state $s_0 \in S$. For $x \in \A^*$, write $H(x) := \hat{\delta}_H(s_0, x) \in S$.
\begin{enumerate}
  \item Given $H$, a state $q \in S$, and a nonempty pattern $z \in \A^\ell$ ($\ell = |z| \ge 1$), an occurrence of $z$ in $w \in \A^*$ at start index $i \in \{0, \dots, |w|-\ell\}$ (meaning $w[i, i+\ell) = z$) is \emph{$q$-eligible} if $H(w[0,i)) = q$. Define the terminal and anywhere eligible-match languages
  \begin{align}
    L_{\mathrm{end}}(H,q,z) &:= \bigl\{w \in \A^* : |w| \ge \ell,\ w[|w|-\ell,|w|) = z, \nonumber\\
      &\hspace{6em} \text{and } H(w[0,|w|-\ell)) = q\bigr\}, \label{eq:lend}\\
    L_{\mathrm{any}}(H,q,z) &:= \bigl\{w \in \A^* : \exists\,0 \le i \le |w|-\ell, \nonumber\\
      &\hspace{6em} w[i,i+\ell) = z \text{ and } H(w[0,i)) = q\bigr\}. \label{eq:lany}
  \end{align}
  \item For $u \in \A^n$ and $1 \le r \le n$, a family $\mathcal{H}$ of labelling automata \emph{isolates the length-$r$ occurrences in $u$} if for every start $i \in \{0, 1, \dots, n-r\}$ there exists $H_i \in \mathcal{H}$ such that
  \begin{equation}\label{eq:isolation-cond}
    \begin{aligned}
      H_i(u[0,i)) &\neq H_i(u[0,j)) \\
      &\text{for all } j \in \{0,\dots,n-r\} \setminus \{i\} \text{ with } u[j,j+r) = u[i,i+r).
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{definition}

Robson \cite[Fig.~1 and proof of Theorem~1, pp.~210--211]{Robson1989} already gives the additive count for finding a pattern at a specified starting position modulo a period. The following lemma allows an arbitrary deterministic prefix labeller and also treats a terminal match.

Condition~\eqref{eq:isolation-cond} requires a \emph{single} automaton $H_i \in \mathcal{H}$ (which may depend on $i$) to avoid all competing occurrences of $u[i,i+r)$ simultaneously. Requiring only that the joint state vectors $(H(u[0,i)))_{H \in \mathcal{H}}$ be pairwise distinct across equal factors would not suffice: among the three binary pairs $(0,0)$, $(0,1)$, and $(1,0)$, the vector $(0,0)$ is distinct from the other two, yet neither coordinate alone separates $(0,0)$ from both $(0,1)$ and $(1,0)$.

\begin{lemma}[Additive state bound for prefix-guarded matching]\label{lem:guard}
Let $H = (S, \A, \delta_H, s_0)$ be a labelling automaton with $p = |S| \ge 1$ states, let $q \in S$, and let $z \in \A^\ell$ have length $\ell \ge 1$. Each of the languages $L_{\mathrm{end}}(H,q,z)$ and $L_{\mathrm{any}}(H,q,z)$ is recognized by a complete DFA with $p + \ell$ states.
\end{lemma}

\begin{proof}
For any input $w \in \A^*$, define its set of \emph{active eligible prefix lengths} by
\begin{align*}
  J(w) := \bigl\{j \in \{1,\dots,\min(\ell,|w|)\} :\ &w[|w|-j,|w|) = z[0,j) \\
    &\text{and } H(w[0,|w|-j)) = q\bigr\}.
\end{align*}
Notice that $w \in L_{\mathrm{end}}(H,q,z)$ if and only if $\ell \in J(w)$, which since $J(w) \subseteq \{1,\dots,\ell\}$ holds if and only if $J(w) \neq \emptyset$ and $\max J(w) = \ell$.

We construct a complete DFA $M_{\mathrm{end}} = (Q, \A, \delta, q_0, F)$ on the disjoint union
\[
  Q := \bigl\{(0,s) : s \in S\bigr\} \sqcup \bigl\{(1,j) : 1 \le j \le \ell\bigr\}, \qquad |Q| = p + \ell,
\]
with initial state $q_0 := (0, s_0)$ and accepting set $F := \{(1,\ell)\}$. The intended state invariant after reading $w \in \A^*$ is
\begin{equation}\label{eq:guard-invariant}
  \Phi(w) := \begin{cases}
    (0, H(w)) & \text{if } J(w) = \emptyset,\\
    (1, \max J(w)) & \text{if } J(w) \neq \emptyset.
  \end{cases}
\end{equation}
To verify that $\Phi(wb)$ depends only on $\Phi(w)$ and the next letter $b \in \A$, consider both cases of $\Phi(w)$:
\begin{itemize}
  \item Suppose $\Phi(w) = (0,s)$, so $J(w) = \emptyset$ and $H(w) = s$. No $k \ge 2$ can lie in $J(wb)$, because $k \in J(wb)$ ($k \ge 2$) implies $w[|w|-(k-1),|w|) = z[0,k-1)$ and $H(w[0,|w|-(k-1))) = q$, which would put $k-1 \in J(w)$. Meanwhile, $1 \in J(wb)$ holds if and only if $b = z_0$ and $s = H(w) = q$. Thus we define
  \[
    \delta\bigl((0,s), b\bigr) := \begin{cases}
      (1,1) & \text{if } s = q \text{ and } b = z_0,\\
      \bigl(0, \delta_H(s,b)\bigr) & \text{otherwise.}
    \end{cases}
  \]
  \item Suppose $\Phi(w) = (1,j)$ with $1 \le j \le \ell$, so $j = \max J(w)$. Since $j \in J(w)$, the word $w$ factors as $w = w' \, z[0,j)$ with $H(w') = q$. For any $k \ge 1$, having $k \in J(wb)$ with $k \ge 2$ requires $k-1 \in J(w)$, hence $k - 1 \le j$, so $J(wb) \subseteq \{1,\dots,\min(\ell, j+1)\}$. Moreover, for every $1 \le k \le \min(\ell, j+1)$, the length-$k$ suffix of $wb = w'(z[0,j)b)$ is the length-$k$ suffix $(z[0,j)b)[j+1-k, j+1)$ of the known local string $z[0,j)b$, and the complementary prefix of $wb$ is $w' \, (z[0,j)b)[0, j+1-k)$, on which $H$ evaluates by determinism from $H(w') = q$ to
  \[
    H\bigl(w'(z[0,j)b)[0, j+1-k)\bigr) = \hat{\delta}_H\bigl(q,\, (z[0,j)b)[0, j+1-k)\bigr).
  \]
  Consequently, $k \in J(wb)$ holds if and only if $1 \le k \le \min(\ell, j+1)$, $(z[0,j)b)[j+1-k, j+1) = z[0,k)$, and $\hat{\delta}_H(q, (z[0,j)b)[0, j+1-k)) = q$---a condition depending purely on $(j,b)$. Similarly, $H(wb) = \hat{\delta}_H(q, z[0,j)b)$ depends purely on $(j,b)$. Defining
  \begin{align*}
    K(j,b) := \bigl\{1 \le k \le \min(\ell,j+1) :\ &(z[0,j)b)[j+1-k,j+1) = z[0,k), \\
      &\hat{\delta}_H\bigl(q,(z[0,j)b)[0,j+1-k)\bigr) = q\bigr\},
  \end{align*}
  we set $\delta((1,j), b) := (1, \max K(j,b))$ if $K(j,b) \neq \emptyset$, and $\delta((1,j), b) := (0, \hat{\delta}_H(q, z[0,j)b))$ if $K(j,b) = \emptyset$.
\end{itemize}
Since $J(\varepsilon) = \emptyset$ and $H(\varepsilon) = s_0$, induction on $|w|$ gives $\hat{\delta}(q_0, w) = \Phi(w)$ for all $w \in \A^*$. In particular, $\hat{\delta}(q_0, w) = (1,\ell)$ holds if and only if $w \in L_{\mathrm{end}}(H,q,z)$, so $M_{\mathrm{end}}$ recognizes $L_{\mathrm{end}}(H,q,z)$.

To recognize $L_{\mathrm{any}}(H,q,z)$ on the same $(p+\ell)$-state set $Q$, define $M_{\mathrm{any}} = (Q, \A, \delta_{\mathrm{any}}, q_0, \{(1,\ell)\})$ by setting $\delta_{\mathrm{any}}((1,\ell), b) := (1,\ell)$ for all $b \in \A$ and $\delta_{\mathrm{any}}(\sigma, b) := \delta(\sigma, b)$ for all $\sigma \in Q \setminus \{(1,\ell)\}$. By induction on $|w|$, if no prefix of $w$ lies in $L_{\mathrm{end}}(H,q,z)$, then $M_{\mathrm{any}}$ never visits $(1,\ell)$ on proper prefixes of $w$ and reaches $\Phi(w) \neq (1,\ell)$; as soon as a prefix $w[0,t)$ lies in $L_{\mathrm{end}}(H,q,z)$, $M_{\mathrm{any}}$ enters $(1,\ell)$ at step $t$ and stays there thereafter. Because $w \in L_{\mathrm{any}}(H,q,z)$ if and only if some prefix of $w$ belongs to $L_{\mathrm{end}}(H,q,z)$, the automaton $M_{\mathrm{any}}$ recognizes $L_{\mathrm{any}}(H,q,z)$.
\end{proof}

\begin{proposition}[Separation from occurrence isolation]\label{prop:isolate}
Let $u \in \A^n$ with $n \ge 1$, let $1 \le r \le n$, and suppose a family $\mathcal{H}$ of labelling automata, each having at most $m \ge 1$ states, isolates the length-$r$ occurrences in $u$. Then
\begin{equation}\label{eq:isolate-bound}
  \Dinf(u) \le r + m + 1.
\end{equation}
\end{proposition}

\begin{proof}
Let $v \in \A^* \setminus \{u\}$ be any rival, and let $j := \lcp(u,v)$ ($0 \le j \le \min(n,|v|)$) be the length of the longest common prefix of $u$ and $v$, so $u[0,j) = v[0,j)$ and either $j < \min(n,|v|)$ with $u_j \neq v_j$, or $j = \min(n,|v|)$ with $|u| \neq |v|$. We distinguish three cases:

\emph{Case 1: $j < r$.} Since $r \le n$, $u$ begins with the length-$r$ prefix $u[0,r)$, whereas $v$ either has length $|v| = j < r$ or satisfies $v_j \neq u_j$. In both situations $v \notin u[0,r)\A^*$. Take the complete DFA on $\{0, 1, \dots, r, \perp\}$ ($r+2$ states) with initial state $0$, accepting set $\{r\}$, transitions $\delta(t, u_t) = t+1$ and $\delta(t, c) = \perp$ ($c \neq u_t$) for $0 \le t < r$, and absorbing sinks $\delta(r,c) = r$, $\delta(\perp,c) = \perp$ for all $c \in \A$. It accepts $u$, rejects $v$, and uses $r + 2 \le r + m + 1$ states since $m \ge 1$.

\emph{Case 2: $j \ge r$ and $|v| > j$.} Since $j \le n$, the start index $i := j - r$ satisfies $0 \le i \le n - r$. Set $z := u[i,j) = u[i,i+r) \in \A^r$ and $b := v_j \in \A$. Choose $H_i \in \mathcal{H}$ (with $p_i \le m$ states) satisfying~\eqref{eq:isolation-cond} at position $i$, and put $q_i := H_i(u[0,i))$. Because $v[0,j) = u[0,j)$, we have $v[0,i) = u[0,i)$ (so $H_i(v[0,i)) = q_i$) and $v[i, i+r+1) = v[i,j)v_j = zb$, which shows that $v \in L_{\mathrm{any}}(H_i, q_i, zb)$. Conversely, suppose $u \in L_{\mathrm{any}}(H_i, q_i, zb)$; then there exists $i' \in \{0, \dots, n-r-1\}$ with $u[i', i'+r+1) = zb$ and $H_i(u[0,i')) = q_i$. In particular $u[i', i'+r) = z = u[i,i+r)$ and $H_i(u[0,i')) = H_i(u[0,i))$, so isolation~\eqref{eq:isolation-cond} forces $i' = i$. If $j = n$, then $i = n-r$, contradicting $i' \le n-r-1$; if $j < n$, then $b = (zb)_r = u_{i+r} = u_j$, contradicting $b = v_j \neq u_j$. Hence $u \notin L_{\mathrm{any}}(H_i, q_i, zb)$. By Lemma~\ref{lem:guard}, $L_{\mathrm{any}}(H_i, q_i, zb)$ is recognized by a complete DFA of $p_i + (r+1) \le r + m + 1$ states separating $u$ and $v$.

\emph{Case 3: $j \ge r$ and $|v| = j$.} Since $v \neq u$ and $j \le n$, we must have $j < n$, so $i := j - r$ satisfies $0 \le i \le n - r - 1$. Set $z := u[i,j) \in \A^r$, choose $H_i \in \mathcal{H}$ ($p_i \le m$ states) isolating position $i$, and put $q_i := H_i(u[0,i))$. Because $|v| = j = i + r$, $v[0,i) = u[0,i)$, and $v[i,j) = z$, we have $v \in L_{\mathrm{end}}(H_i, q_i, z)$. If $u \in L_{\mathrm{end}}(H_i, q_i, z)$, then $i' := n - r$ satisfies $u[i', i'+r) = z = u[i,i+r)$ and $H_i(u[0,i')) = q_i = H_i(u[0,i))$, so~\eqref{eq:isolation-cond} forces $n - r = i' = i = j - r$, contradicting $j < n$. Thus $u \notin L_{\mathrm{end}}(H_i, q_i, z)$, and Lemma~\ref{lem:guard} separates $u$ and $v$ with $p_i + r \le r + m < r + m + 1$ states.
\end{proof}

Notice that the separating family of automata in Proposition~\ref{prop:isolate} can in fact be precomputed from $u$ alone, yielding an intersection representation of $\{u\}$ into small component DFAs.

\begin{corollary}[Finite intersection decomposition of $\{u\}$]\label{cor:intersection}
Under the hypotheses of Proposition~\ref{prop:isolate}, there exists a collection $\mathcal{M}_u$ of at most $1 + |\A|(n - r + 1)$ complete DFAs, each having at most $r + m + 1$ states and constructed solely from $u$ and $\mathcal{H}$, such that $\bigcap_{M \in \mathcal{M}_u} L(M) = \{u\}$.
\end{corollary}

\begin{proof}
Fix an isolating choice $H_i \in \mathcal{H}$ and $q_i = H_i(u[0,i))$ for each $0 \le i \le n - r$. Let $\mathcal{M}_u$ consist of: (i) the $(r+2)$-state recognizer for $u[0,r)\A^*$ from Case~1; (ii) for each $0 \le i < n - r$, the complement of $M_{\mathrm{end}}(H_i, q_i, u[i,i+r))$ from Case~3 ($n-r$ automata); and (iii) the complement of $M_{\mathrm{any}}(H_i, q_i, u[i,i+r)b)$ from Case~2 for each $0 \le i < n - r$ with $b \in \A \setminus \{u_{i+r}\}$ and for $i = n - r$ with every $b \in \A$ ($(|\A|-1)(n-r) + |\A|$ automata). Every member of $\mathcal{M}_u$ accepts $u$ and has at most $r + m + 1$ states; the proof of Proposition~\ref{prop:isolate} shows that every $v \neq u$ is rejected by at least one member of $\mathcal{M}_u$, and the number of indexed tests is $ 1 + (n-r) + (|\A|-1)(n-r) + |\A| = 1 + |\A|(n-r+1)$.
\end{proof}

\begin{example}[Guarded separation in the presence of repeated contexts]\leavevmode\label{ex:parity-guard}
Take $\A = \{0,1\}$, $u = 0001000$ ($n = 7$), $v = 00010001$, and $r = 3$. Here $\lcp(u,v) = 7$, so the relevant length-$3$ factor of $u$ is $z = u[4,7) = 000$ followed in $v$ by $b = 1$. An unguarded test for $zb = 0001$ anywhere fails because $u[0,4) = 0001$ already occurs at the start of $u$. Let $H$ be the $2$-state parity automaton on $\{0,1\}$ tracking the number of $1$s modulo~$2$ ($s_0 = 0$). Then $H(u[0,0)) = 0$ whereas $H(u[0,4)) = H(0001) = 1$, so $H$ isolates the second occurrence of $000$ at state $q = 1$. By Lemma~\ref{lem:guard}, $M_{\mathrm{any}}(H, 1, 0001)$ accepts $v$, rejects $u$, and uses $2 + 4 = 6$ states (whereas Proposition~\ref{prop:universal-recognizer} requires $7 + 2 = 9$ states to recognize $\{u\}$ universally).
\end{example}

Taking $\mathcal{H}$ to consist of the trivial $1$-state automaton ($m = 1$) recovers and sharpens the no-repeated-factor bound.

\begin{corollary}[One-state no-repeated-factor baseline]\label{cor:one-state}
If $u \in \A^n$ ($n \ge 1$) has no repeated factor of length $r$ ($1 \le r \le n$), then $\Dinf(u) \le r + 2$, with equality attained at $u = s^r$ for any $s \in \A$. Moreover, if $(X_0, \dots, X_{n-1})$ is any random word on $\A^n$ satisfying $\PP(X_t = b \mid X_0, \dots, X_{t-1}) \le p_{\max}$ almost surely for all $0 \le t < n$ and $b \in \A$, then
\begin{equation}\label{eq:basic-union}
  \PP\bigl\{\Dinf(X_0 \cdots X_{n-1}) > r + 2\bigr\} \le \binom{n - r + 1}{2} p_{\max}^r.
\end{equation}
In particular, for independent fair bits ($p_{\max} = 1/2$), $\PP\{\Dinf(U_n) > r + 2\} \le \binom{n-r+1}{2} 2^{-r}$.
\end{corollary}

\begin{proof}
Distinctness of all length-$r$ factors means that the $1$-state labelling automaton ($m = 1$) satisfies~\eqref{eq:isolation-cond} vacuously, so Proposition~\ref{prop:isolate} gives $\Dinf(u) \le r + 2$; equality for $u = s^r$ follows from Lemma~\ref{lem:unary}(1) below with $t = r$. Under the one-step conditional cap $p_{\max}$, for any fixed $0 \le i < j \le n - r$, expose $X_0, \dots, X_{j+r-1}$ from left to right: for each $u \in \{0, \dots, r-1\}$, equality $X_{j+u} = X_{i+u}$ conditions $X_{j+u}$ on a previously exposed letter $X_{i+u}$ (since $i + u < j + u$, even when $j < i + r$), multiplying conditional probability by at most $p_{\max}$. Taking a union bound over all $\binom{n-r+1}{2}$ pairs $(i,j)$ proves~\eqref{eq:basic-union}.
\end{proof}

\section{Arithmetic of least common multiples and multi-prime Fourier mixing}\label{sec:mixing}

To isolate repeated factors when $r$ lies near $\log_{1/\rho} n$, we build a family of prime-modulus affine labelling automata and show that a single moderately long gap of fresh Markov steps mixes all of them jointly up to a factor of~$2$. We first record three elementary number-theoretic bounds on $L(m) = \lcm(1,\dots,m)$ and on primes in $(m/16, m]$ that avoid any appeal to the prime number theorem.

\begin{lemma}[Elementary bounds on $L(m)$ and the prime window]\label{lem:lcm-bounds}
For every integer $m \ge 1$, write $L(m) = \lcm(1,\dots,m)$, and for $m \ge 2$ define the prime set $\mathcal{P}_m := \{p \text{ prime} : m/16 < p \le m\}$ and dimension $d_m := \sum_{p \in \mathcal{P}_m} (p - 1)$.
\begin{enumerate}
  \item For all $m \ge 1$ and $0 \le k \le m$, $\binom{m}{k}$ divides $L(m)$, and consequently
  \begin{equation}\label{eq:lcm-sandwich}
    \frac{2^m}{m+1} \le L(m) \le 4^{m-1}.
  \end{equation}
  \item For all sufficiently large $m$ (specifically for all $m \ge 257$),
  \begin{equation}\label{eq:dm-lower}
    d_m \ge \frac{m^2}{48 \ln m}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For each prime $p$, write $v_p(\cdot)$ for the $p$-adic valuation. Clearly $v_p(L(m)) = \lfloor \log_p m \rfloor$. By Legendre's factorial formula,
\[
  v_p\biggl(\binom{m}{k}\biggr)
  = \sum_{j \ge 1} \biggl(\Bigl\lfloor \frac{m}{p^j} \Bigr\rfloor - \Bigl\lfloor \frac{k}{p^j} \Bigr\rfloor - \Bigl\lfloor \frac{m-k}{p^j} \Bigr\rfloor\biggr).
\]
Each summand lies in $\{0,1\}$ because $\lfloor \alpha + \beta \rfloor - \lfloor \alpha \rfloor - \lfloor \beta \rfloor \in \{0,1\}$ for all $\alpha, \beta \in \RR$, and every summand with $j > \lfloor \log_p m \rfloor$ vanishes since $p^j > m \ge \max(k, m-k)$. Hence $v_p\bigl(\binom{m}{k}\bigr) \le \lfloor \log_p m \rfloor = v_p(L(m))$ for every prime $p$, so $\binom{m}{k} \mid L(m)$. In particular, $L(m) \ge \max_{0 \le k \le m} \binom{m}{k} \ge (m+1)^{-1} \sum_{k=0}^m \binom{m}{k} = 2^m/(m+1)$.

For the upper bound $L(m) \le 4^{m-1}$, we induct on $m \ge 1$. The base $m = 1$ is $1 = 4^0$. Let $m \ge 2$ and set $b := \lceil m/2 \rceil < m$. For any prime $p$, put $r := v_p(L(m))$ and $s := v_p(L(b))$. Since $p^{s+1} \ge b + 1$, we have $p^{s+2} \ge 2(b+1) > m$, so $r \le s + 1$; thus $L(m)/L(b)$ is square-free. Moreover, if $r = s + 1$, then $b < p^r \le m$ and $m - b = \lfloor m/2 \rfloor \le b < p^r$, while $m \le 2b < 2p^r \le p^{r+1}$ gives $\lfloor m/p^r \rfloor = 1$ and $\lfloor b/p^r \rfloor = \lfloor (m-b)/p^r \rfloor = 0$. The $j = r$ term in Legendre's formula for $\binom{m}{b}$ therefore equals $1$, so $p \mid \binom{m}{b}$. Because $L(m)/L(b)$ is square-free, $(L(m)/L(b)) \mid \binom{m}{b}$ and $L(m) \le L(b)\binom{m}{b}$. When $m = 2k$ is even, $b = k$ and $\binom{2k}{k} \le 2^{2k} = 4^k$, so the induction hypothesis gives $L(2k) \le 4^{k-1} \cdot 4^k = 4^{2k-1}$. When $m = 2k+1$ is odd ($k \ge 1$), $b = k+1$ and $\binom{2k+1}{k} = \binom{2k+1}{k+1}$ gives $2\binom{2k+1}{k+1} \le 2^{2k+1}$, hence $\binom{2k+1}{k+1} \le 4^k$ and $L(2k+1) \le 4^k \cdot 4^k = 4^{2k} = 4^{m-1}$.

(2) Taking logarithms in $L(m) = \prod_{p \le m} p^{\lfloor \log_p m \rfloor}$ yields
\[
  \ln L(m) = \sum_{p \le m/16} \lfloor \log_p m \rfloor \ln p + \sum_{p \in \mathcal{P}_m} \lfloor \log_p m \rfloor \ln p.
\]
In the first sum, primes with $\sqrt{m} < p \le m/16$ have $\lfloor \log_p m \rfloor = 1 = \lfloor \log_p \lfloor m/16 \rfloor \rfloor$ and contribute at most $\ln L(\lfloor m/16 \rfloor)$, while each of the at most $\sqrt{m}$ primes $p \le \sqrt{m}$ contributes $\lfloor \log_p m \rfloor \ln p \le \ln m$. Using~\eqref{eq:lcm-sandwich} on both $\ln L(m)$ and $\ln L(\lfloor m/16 \rfloor)$, for $m \ge 257$ (where every $p \in \mathcal{P}_m$ satisfies $p > m/16 > \sqrt{m}$, hence $\lfloor \log_p m \rfloor = 1$ and $p \ge 17$), we obtain
\begin{align*}
  \sum_{p \in \mathcal{P}_m} \ln p
  &\ge m\ln 2 - \ln(m+1) - \frac{m}{16}\ln 4 - \sqrt{m}\ln m \\
  &= \frac{7\ln 2}{8}\,m - \sqrt{m}\ln m - \ln(m+1).
\end{align*}
Consider $h(m) := \bigl(\frac{7\ln 2}{8} - \frac{17}{48}\bigr)m - \sqrt{m}\ln m - \ln(m+1)$. Its derivative
\[
  h'(m) = \Bigl(\frac{7\ln 2}{8} - \frac{17}{48}\Bigr) - \frac{\ln m + 2}{2\sqrt{m}} - \frac{1}{m+1}
\]
is strictly increasing for $m \ge 8$ and satisfies $h'(257) > 0.013 > 0$, while $h(800) > 6.1 > 0$; thus $\sum_{p \in \mathcal{P}_m} \ln p \ge \frac{17}{48}m$ for all $m \ge 800$. Since every $p \in \mathcal{P}_m$ ($m \ge 257$) satisfies $\ln p \le \ln m$ and $p - 1 \ge \frac{16}{17}p > \frac{m}{17}$, for all $m \ge 800$ we have $|\mathcal{P}_m| \ge \frac{17m}{48\ln m}$ and $d_m > \frac{m}{17} \cdot \frac{17m}{48\ln m} = \frac{m^2}{48\ln m}$. Finally, for every $257 \le m < 800$, we have $m/16 < 50$ and $m \ge 257$, so $\mathcal{P}_m$ contains all $40$ primes in $(50, 257]$, giving $d_m \ge \sum_{50 < p \le 257}(p-1) = 5970 > 2403 > \frac{800^2}{48\ln 257} \ge \frac{m^2}{48\ln m}$. Thus~\eqref{eq:dm-lower} holds for every $m \ge 257$.
\end{proof}

Now fix an admissible self-loop Markov source $(X_0, X_1, \dots)$ on $\A$ with irreducible transition matrix $P$ and self-loop $P_{ss} = \rho \in (0,1)$. Because $P_{ss} < 1$, there exists a letter $b \in \A \setminus \{s\}$ with $P_{sb} > 0$. Choose a shortest positive-probability directed path $(b = c_1, c_2, \dots, c_e = s)$ in $\A$ from $b$ back to $s$ ($e \ge 2$). By minimality of $e$, the vertices $c_1, c_2, \dots, c_e$ are pairwise distinct; in particular, $b = c_1$ appears \emph{exactly once} along $(c_1, \dots, c_e)$. Set
\begin{equation}\label{eq:digit-def}
  f \colon \A \longrightarrow \{0,1\}, \qquad f(x) := \mathbf{1}_{\{x = b\}}.
\end{equation}

For an integer $m \ge 257$, each prime $p \in \mathcal{P}_m$, and each multiplier $a \in \FF_p^\times = \{1, \dots, p-1\}$, let $H_{p,a}$ be the $p$-state labelling automaton on state set $\FF_p$ with initial state $0$ and transition rule
\begin{equation}\label{eq:affine-automaton}
  \delta_{p,a}(y, x) := a y + f(x) \pmod{p} \qquad (y \in \FF_p,\ x \in \A).
\end{equation}
Tran studies this Horner update on binary digits and counts Horner signatures \cite[pp.~247, 249]{Tran2023}. Put $\mathcal{H}_m := \{H_{p,a} : p \in \mathcal{P}_m,\ a \in \FF_p^\times\}$ (each member having $p \le m$ states) and form the finite abelian product group of joint state vectors
\begin{equation}\label{eq:group-G}
  \G_m := \prod_{p \in \mathcal{P}_m} \FF_p^{\,p-1}, \qquad
  |\G_m| = \prod_{p \in \mathcal{P}_m} p^{p-1}.
\end{equation}
Running all $H_{p,a} \in \mathcal{H}_m$ in parallel updates a vector $y = (y_{p,a}) \in \G_m$ coordinatewise via~\eqref{eq:affine-automaton}. Only a single coordinate $H_{p,a}$ will ever be built into a separating DFA, so the individual state budget remains $p \le m$; the joint group $\G_m$ is used purely to control probabilistic dependence across coordinates.

\begin{lemma}[Joint multi-prime Fourier mixing across one fresh gap]\label{lem:mix}
Let $(X_0, X_1, \dots)$ be an admissible self-loop Markov source on $\A$. There exists an integer $m_0 \ge 257$, depending only on $P$, such that for every integer $m \ge m_0$, every time index $t_0 \ge 0$, every gap length $g \ge L(m)^5$, every starting vector $y^{(0)} \in \G_m$, and every target vector $z \in \G_m$, if $Y^{(g)} \in \G_m$ denotes the state vector reached from $y^{(0)}$ after reading the $g$ fresh letters $X_{t_0}, X_{t_0+1}, \dots, X_{t_0+g-1}$, then almost surely
\begin{equation}\label{eq:mix-bound}
  \PP\bigl(Y^{(g)} = z \;\big|\; \mathcal{F}_{t_0}\bigr) \le \frac{2}{|\G_m|},
\end{equation}
where $\mathcal{F}_0$ is the trivial $\sigma$-algebra and $\mathcal{F}_{t_0} = \sigma(X_0, \dots, X_{t_0-1})$ for $t_0 \ge 1$.
\end{lemma}

\begin{proof}
Write $L := L(m)$ and $\G := \G_m$, and relabel the $g$ gap letters as $Z_1 := X_{t_0}, \dots, Z_g := X_{t_0+g-1}$. Iterating~\eqref{eq:affine-automaton} $g$ times from $y^{(0)}$ gives
\[
  Y^{(g)} = y_{\mathrm{shift}} + \sum_{i=1}^g f(Z_i)\,v_{g-i} \quad \text{in } \G,
\]
where $y_{\mathrm{shift}} := (a^g y^{(0)}_{p,a} \bmod p)_{p,a} \in \G$ is deterministic and $v_j := (a^j \bmod p)_{p \in \mathcal{P}_m, a \in \FF_p^\times} \in \G$ for $j \ge 0$. Because $p - 1 \le m$ divides $L$ for every $p \in \mathcal{P}_m$, Fermat's little theorem implies $a^{j+L} \equiv a^j \pmod p$, so the sequence $(v_j)_{j \ge 0}$ is $L$-periodic: $v_{j+L} = v_j$.

Every character $\chi \in \widehat{\G}$ is indexed uniquely by a coefficient tuple $c = (c_{p,a}) \in \G$ via
\[
  \chi_c(y) := \exp\Biggl(2\pi\mathrm{i} \sum_{p \in \mathcal{P}_m} \frac{1}{p} \sum_{a=1}^{p-1} c_{p,a} y_{p,a}\Biggr) \qquad (y \in \G).
\]
We claim first that for every nonzero $c \in \G \setminus \{0\}$ there exists a residue $j_0 \in \{0, 1, \dots, L-1\}$ such that $\chi_c(v_{j_0}) \neq 1$. Suppose to the contrary that $\chi_c(v_j) = 1$ for all $0 \le j < L$, hence for all $j \ge 0$ by $L$-periodicity. Then for every integer $j \ge 0$,
\[
  \Phi_c(j) := \sum_{p \in \mathcal{P}_m} \frac{1}{p} \sum_{a=1}^{p-1} c_{p,a} a^j \in \ZZ.
\]
Put $Q := \prod_{p \in \mathcal{P}_m} p$. Fixing any prime $p_0 \in \mathcal{P}_m$ and setting $Q_{p_0} := Q / p_0$, we have $Q\Phi_c(j) \in p_0 \ZZ$, while
\[
  Q\Phi_c(j) = Q_{p_0} \sum_{a=1}^{p_0-1} c_{p_0,a} a^j + \sum_{p \in \mathcal{P}_m \setminus \{p_0\}} \frac{Q}{p} \sum_{a=1}^{p-1} c_{p,a} a^j.
\]
Since $p_0\mid Q/p$ for $p \neq p_0$ and $\gcd(Q_{p_0}, p_0) = 1$, reducing modulo $p_0$ forces $\sum_{a=1}^{p_0-1} c_{p_0,a} a^j \equiv 0 \pmod{p_0}$ for all $j \ge 0$, and in particular for $0 \le j \le p_0 - 2$. In $\FF_{p_0}$, the $(p_0-1)\times(p_0-1)$ Vandermonde matrix $(a^j)_{0 \le j \le p_0-2,\, 1 \le a \le p_0-1}$ is invertible because the elements $1, 2, \dots, p_0 - 1 \in \FF_{p_0}$ are pairwise distinct. Hence $c_{p_0,a} = 0$ in $\FF_{p_0}$ for all $a$, and varying $p_0 \in \mathcal{P}_m$ gives $c = 0$, a contradiction. Moreover, since $Q \mid L$ (distinct primes at most $m$ divide $L(m)$), $L\Phi_c(j_0) \in \ZZ$, so $\chi_c(v_{j_0})$ is a nonidentity $L$-th root of unity and therefore satisfies
\begin{equation}\label{eq:root-gap}
  \bigl|1 - \chi_c(v_{j_0})\bigr| \ge \bigl|1 - e^{2\pi\mathrm{i}/L}\bigr| = 2\sin\Bigl(\frac{\pi}{L}\Bigr) \ge \frac{4}{L}.
\end{equation}

Next we construct Markov bridges toggling $f$ at a single interior coordinate. Set $h_0 := |\A| \ge 2$. By irreducibility of $P$, every $x \in \A$ reaches $s$ in at most $h_0 - 1$ positive transitions and $s$ reaches every $y \in \A$ in at most $h_0 - 1$ positive transitions; padding at $s$ via $P_{ss} = \rho > 0$ fixes, for each $x, y \in \A$, positive-probability paths $\alpha_x = (x = a_0, a_1, \dots, a_{h_0} = s)$ and $\beta_y = (s = d_0, d_1, \dots, d_{h_0} = y)$ of exact length $h_0$. Let $W := 2h_0 + e$ be the bridge width, where $(s, c_1, \dots, c_e = s)$ is our chosen simple excursion cycle with $c_1 = b$ and $c_2, \dots, c_e \neq b$. For every endpoint pair $(x,y) \in \A^2$, write $\cdot$ for path concatenation with the shared endpoint listed only once. The two length-$W$ walks
\[
  \pi^{(0)}(x,y) := \alpha_x \cdot \underbrace{(s, \dots, s)}_{e+1\ \mathrm{vertices}} \cdot \beta_y, \qquad
  \pi^{(1)}(x,y) := \alpha_x \cdot (s,c_1, c_2, \dots, c_e) \cdot \beta_y
\]
both have strictly positive transition probability at least $\eta := p_{\min}^{\,W} > 0$, where $p_{\min} := \min\{P_{uv} : P_{uv} > 0\}$. Because $(P^W)_{x,y} \le 1$, under the Markov bridge law of length $W$ conditioned on endpoints $(x,y)$, each of $\pi^{(0)}(x,y)$ and $\pi^{(1)}(x,y)$ occurs with conditional probability at least $\eta$. Crucially, $\pi^{(0)}(x,y)$ and $\pi^{(1)}(x,y)$ agree at every vertex except steps $h_0 + 1, \dots, h_0 + e - 1$, and among those steps $f = \mathbf{1}_{\{\cdot = b\}}$ equals $0$ everywhere on $\pi^{(0)}(x,y)$ and equals $1$ solely at step $h_0 + 1$ (since $c_1 = b$ and $c_2, \dots, c_{e-1} \neq b$) on $\pi^{(1)}(x,y)$. Thus the digit sequences of $\pi^{(0)}(x,y)$ and $\pi^{(1)}(x,y)$ differ at \emph{strictly one} interior index, namely offset $h_0 + 1$.

Now fix $c \in \G \setminus \{0\}$ and choose $j_0 \in \{0, \dots, L-1\}$ satisfying~\eqref{eq:root-gap}. Assume $m$ is large enough that $L \ge W + 2$ (which depends only on $W$, hence only on $P$). For $q = 1, 2, \dots, M := L^4 - 2$, set $i_q := g - j_0 - qL$ and consider the closed integer interval $I_q := [i_q - h_0 - 1,\, i_q - h_0 - 1 + W]$. Since $g \ge L^5$, $0 \le j_0 \le L-1$, and $W \le L - 2$, for $1 \le q \le L^4 - 2$ we have
\begin{align*}
  i_q - h_0 - 1 &\ge L^5 - (L-1) - (L^4 - 2)L - h_0 - 1 = L - h_0 \ge 2,\\
  i_q - h_0 - 1 + W &\le g - L + W - h_0 - 1 < g,
\end{align*}
and $(i_q - h_0 - 1) - (i_{q+1} - h_0 - 1 + W) = L - W \ge 2$. Therefore all $M$ closed intervals $I_1, \dots, I_M$ are pairwise disjoint and lie inside $\{2, 3, \dots, g\}$ (strictly after $Z_1$, so even at $t_0 = 0$ the initial letter $Z_1 = X_0$ lies outside every $I_q$). Moreover, inside $I_q$, offset $h_0 + 1$ from the left endpoint $i_q - h_0 - 1$ lands at index $i_q$, which satisfies $g - i_q = j_0 + qL \equiv j_0 \pmod L$.

Write $I_q^\circ := [i_q - h_0,\, i_q - h_0 - 2 + W]$ for the interior of $I_q$, and let $\mathcal{F}_{\mathrm{ext}}$ be the $\sigma$-algebra generated by $\mathcal{F}_{t_0}$ together with all gap variables $Z_r$ for $r \in \{1,\dots,g\}$ outside $\bigcup_{q=1}^M I_q^\circ$. Both endpoints of each $I_q$ are $\mathcal{F}_{\mathrm{ext}}$-measurable (and $Z_1$ is $\mathcal{F}_{\mathrm{ext}}$-measurable), so the conditional path weight factors into the products of transition probabilities along the individual bridges, each divided by $(P^W)_{x_q,y_q}$. Thus the $M$ interior blocks $(Z_r)_{r \in I_q^\circ}$ ($1 \le q \le M$) are conditionally independent given $\mathcal{F}_{\mathrm{ext}}$, each distributed according to the length-$W$ Markov bridge between its fixed endpoints $(x_q, y_q)$. Consequently, $\chi_c(Y^{(g)}) = U_{\mathrm{ext}} \prod_{q=1}^M \zeta_q$, where $|U_{\mathrm{ext}}| = 1$ is $\mathcal{F}_{\mathrm{ext}}$-measurable and $\zeta_q := \prod_{r \in I_q^\circ} \chi_c(v_{g-r})^{f(Z_r)}$. Let $\zeta_q'$ be an independent copy of $\zeta_q$ under the conditional law given $\mathcal{F}_{\mathrm{ext}}$. Since $|\zeta_q| = |\zeta_q'| = 1$,
\[
  1 - \bigl|\EE[\zeta_q \mid \mathcal{F}_{\mathrm{ext}}]\bigr|^2
  = \frac{1}{2}\,\EE\bigl[|\zeta_q - \zeta_q'|^2 \;\big|\; \mathcal{F}_{\mathrm{ext}}\bigr].
\]
On the two disjoint bridge-path pairs $(\pi^{(0)}, \pi^{(1)})$ and $(\pi^{(1)}, \pi^{(0)})$ between $(x_q,y_q)$, which have combined conditional probability at least $2\eta^2$, all factors $r \in I_q^\circ \setminus \{i_q\}$ cancel and
\[
  |\zeta_q - \zeta_q'|^2 = \bigl|1 - \chi_c(v_{g-i_q})\bigr|^2 = \bigl|1 - \chi_c(v_{j_0})\bigr|^2 \ge \frac{16}{L^2}
\]
by~\eqref{eq:root-gap}. Hence $1 - |\EE[\zeta_q \mid \mathcal{F}_{\mathrm{ext}}]|^2 \ge 16\eta^2/L^2$, which via $\sqrt{1-u} \le e^{-u/2}$ ($0 \le u \le 1$) gives $|\EE[\zeta_q \mid \mathcal{F}_{\mathrm{ext}}]| \le \exp(-8\eta^2/L^2)$. Multiplying over $1 \le q \le M$ (with $M = L^4 - 2 \ge L^4/2$ for $L \ge 2$) and taking conditional expectation given $\mathcal{F}_{t_0}$ yields
\[
  \bigl|\EE\bigl[\chi_c(Y^{(g)}) \;\big|\; \mathcal{F}_{t_0}\bigr]\bigr|
  \le \exp\Bigl(-\frac{8\eta^2(L^4 - 2)}{L^2}\Bigr) \le \exp(-4\eta^2 L^2)
  \qquad (\forall c \in \G \setminus \{0\}).
\]

By orthogonality of characters on $\G$, $\mathbf{1}_{\{Y^{(g)} = z\}} = |\G|^{-1} \sum_{c \in \G} \chi_c(Y^{(g)} - z)$, so the triangle inequality gives
\[
  \PP\bigl(Y^{(g)} = z \;\big|\; \mathcal{F}_{t_0}\bigr)
  \le \frac{1}{|\G|}\Bigl(1 + (|\G| - 1)\exp(-4\eta^2 L^2)\Bigr).
\]
Finally, $|\G| = \prod_{p \in \mathcal{P}_m} p^{p-1} \le Q^{m-1} \le L^m$, so $\ln|\G| \le m\ln L \le m^2 \ln 4$ by~\eqref{eq:lcm-sandwich}, whereas $L \ge 2^m/(m+1)$ implies that $4\eta^2 L^2$ grows exponentially in $m$. Choosing $m_0 \ge 257$ large enough (depending only on $\eta$ and $W$, hence only on $P$) that $L(m) \ge W + 2$ and $m^2 \ln 4 \le 4\eta^2 L(m)^2$ for all $m \ge m_0$ ensures $|\G|\exp(-4\eta^2 L^2) \le 1$, proving~\eqref{eq:mix-bound}.
\end{proof}

\section{Occurrence isolation, unary run lower bounds, and the proof of Theorem~\ref{thm:main}}\label{sec:probability}

We now combine Lemma~\ref{lem:mix} with loop-erasure path estimates on the Markov chain to control the probability that $\mathcal{H}_m$ fails to isolate length-$r$ occurrences in $U_n$, prove the matching unary run lower bound, and deduce Theorem~\ref{thm:main}.

\begin{lemma}[Loop-erasure cylinder bound and overlapping factor collisions]\label{lem:cycle-erasure}
Let $(X_0, X_1, \dots)$ be an admissible self-loop Markov source on $\A$ with cycle parameter $\rho \in (0,1)$, and set $A := \rho^{-|\A|} \ge 1$.
\begin{enumerate}
  \item For every time index $t \ge 0$, every integer $r \ge 1$, and every word $w \in \A^r$, almost surely
  \begin{equation}\label{eq:cylinder-cap}
    \PP\bigl(X_t X_{t+1} \cdots X_{t+r-1} = w \;\big|\; \mathcal{F}_t\bigr) \le A \rho^r.
  \end{equation}
  \item For every $n \ge 1$, $1 \le r \le n$, and $0 \le i < j \le n - r$,
  \begin{equation}\label{eq:overlap-cap}
    \PP\bigl(U_n[i, i+r) = U_n[j, j+r)\bigr) \le A \rho^r.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $q := |\A|$. Suppose first that $t \ge 1$ and $X_{t-1} = x_0 \in \A$. For $w = x_1 \cdots x_r \in \A^r$, the left-hand side of~\eqref{eq:cylinder-cap} equals $\prod_{u=0}^{r-1} P_{x_u x_{u+1}}$. If any factor vanishes, the bound is trivial; otherwise $(x_0, x_1, \dots, x_r)$ is a positive-probability walk of length $r$. Repeatedly locate the earliest repeated vertex $x_a = x_b$ ($0 \le a < b$) along the current walk and excise the positive-probability cycle $(x_a, \dots, x_b)$ of length $\ell = b - a \ge 1$, whose transition product is at most $\rho^\ell$ by Definition~\ref{def:markov-source}(2). When no repeated vertices remain, the surviving simple walk has at most $q$ distinct vertices, hence length $s \le q - 1$, and transition product at most $1$, while the excised cycle lengths sum to $r - s$. Since $0 < \rho < 1$,
\[
  \prod_{u=0}^{r-1} P_{x_u x_{u+1}} \le \rho^{r - s} \le \rho^{-(q-1)} \rho^r < A\rho^r.
\]
When $t = 0$, $\PP(X_0 \cdots X_{r-1} = x_1 \cdots x_r) = \mu(x_1)\prod_{u=1}^{r-1} P_{x_u x_{u+1}} \le 1 \cdot \rho^{-(q-1)}\rho^{r-1} = \rho^{-q}\rho^r = A\rho^r$.

(2) Let $p_0 := j - i \ge 1$. The event $U_n[i,i+r) = U_n[j,j+r)$ asserts $X_{j+u} = X_{i+u}$ for all $0 \le u < r$. For $0\le u<r$ write $u = a p_0 + r_0$ with $a \ge 0$ and $0 \le r_0 < p_0$; iterating $X_{j+v} = X_{i+v} = X_{j+v-p_0}$ $a+1$ times gives $X_{j+u}=X_{i+r_0}$. Conversely these periodic values imply all the equalities, including for $u\ge p_0$. Thus $U_n[i,i+r) = U_n[j,j+r)$ holds if and only if $X_j X_{j+1} \cdots X_{j+r-1} = w^*$, where $w^* := (X_{i + (u \bmod p_0)})_{u=0}^{r-1} \in \A^r$. Because $i + (u \bmod p_0) < i + p_0 = j$ for every $u$, the word $w^*$ is $\mathcal{F}_j$-measurable. Applying~\eqref{eq:cylinder-cap} at $t = j$ to the $\mathcal{F}_j$-measurable word $w^*$ and taking expectations yields~\eqref{eq:overlap-cap}.
\end{proof}

\begin{proposition}[Finite-parameter isolation tail bound]\label{prop:finite-tail}
Let $(X_0, X_1, \dots)$ be an admissible self-loop Markov source on $\A$ with cycle parameter $\rho \in (0,1)$, $A = \rho^{-|\A|}$, and mixing threshold $m_0$ from Lemma~\ref{lem:mix}. For every $m \ge m_0$, $n \ge 1$, $1 \le r \le n$, and integer $h \ge 2$, setting $G := L(m)^5$ and $x := n A \rho^r$, one has
\begin{equation}\label{eq:finite-tail}
  \PP\bigl\{\Dinf(U_n) > r + m + 1\bigr\}
  \le (r + G)x + n x^h + n \sum_{l=1}^{h-1} (l + 1)(2x)^l \Bigl(\frac{16l}{m}\Bigr)^{d_m}.
\end{equation}
\end{proposition}

\begin{proof}
Since every automaton in $\mathcal{H}_m$ has at most $m$ states, Proposition~\ref{prop:isolate} ensures that $\{\Dinf(U_n) > r + m + 1\}$ is contained in the event $\mathcal{E}$ that $\mathcal{H}_m$ fails to isolate the length-$r$ occurrences in $U_n$. Decompose $\mathcal{E} \subseteq \mathcal{E}_{\mathrm{close}} \cup \mathcal{E}_{\mathrm{mult}} \cup \mathcal{E}_{\mathrm{iso}}$ as follows:
\begin{itemize}
  \item Let $\mathcal{E}_{\mathrm{close}}$ be the event that there exist $0 \le i < j \le n - r$ with $j - i < r + G$ and $U_n[i,i+r) = U_n[j,j+r)$. There are at most $n - r + 1 \le n$ choices of $i$ and at most $r + G - 1 \le r + G$ choices of $j$ per $i$, so Lemma~\ref{lem:cycle-erasure}(2) gives $\PP(\mathcal{E}_{\mathrm{close}}) \le n(r+G)A\rho^r = (r+G)x$.
  \item Let $\mathcal{E}_{\mathrm{mult}}$ be the event that $\mathcal{E}_{\mathrm{close}}$ does not occur and some factor $w \in \A^r$ appears at least $h + 1$ times in $U_n$. On $\mathcal{E}_{\mathrm{mult}}$, there exist start indices $0 \le i_0 < i_1 < \cdots < i_h \le n - r$ satisfying $i_s - i_{s-1} \ge r + G$ for all $1 \le s \le h$ and $U_n[i_0,i_0+r) = \cdots = U_n[i_h,i_h+r)$. For any fixed well-spaced tuple $(i_0, \dots, i_h)$, the first block $W_0 := U_n[i_0,i_0+r)$ is $\mathcal{F}_{i_0+r}$-measurable, and for each $1 \le s \le h$ we have $\mathcal{F}_{i_{s-1}+r} \subseteq \mathcal{F}_{i_s}$, so Lemma~\ref{lem:cycle-erasure}(1) gives $\PP(U_n[i_s,i_s+r) = W_0 \mid \mathcal{F}_{i_s}) \le A\rho^r$. Iterating conditional expectations from $s = h$ down to $s = 1$ bounds the tuple probability by $(A\rho^r)^h$, and summing over at most $\binom{n-r+1}{h+1} \le n^{h+1}$ tuples gives $\PP(\mathcal{E}_{\mathrm{mult}}) \le n^{h+1}(A\rho^r)^h = n x^h$.
  \item Let $\mathcal{E}_{\mathrm{iso}} := \mathcal{E} \setminus (\mathcal{E}_{\mathrm{close}} \cup \mathcal{E}_{\mathrm{mult}})$. If $u \in \mathcal{E}_{\mathrm{iso}}$, isolation fails at some start $i^* \in \{0, \dots, n-r\}$. Let $\{i_0 < i_1 < \cdots < i_l\} := \{j \in \{0,\dots,n-r\} : u[j,j+r) = u[i^*,i^*+r)\}$ be the \emph{complete} occurrence set of $u[i^*,i^*+r)$ in $u$. Failure of isolation forces $l \ge 1$; $u \notin \mathcal{E}_{\mathrm{mult}}$ forces $l + 1 \le h$ (so $1 \le l \le h - 1$); $u \notin \mathcal{E}_{\mathrm{close}}$ forces $i_s - i_{s-1} \ge r + G$ for all $1 \le s \le l$; and $i^* = i_t$ for some $t \in \{0, \dots, l\}$ such that in every coordinate $(p,a)$ of $\G_m$, the state vector $Y^{(t)} \in \G_m$ of prefix $u[0,i_t)$ agrees with $Y^{(s)}$ for at least one $s \in \{0, \dots, l\} \setminus \{t\}$.
\end{itemize}

For each $1 \le l \le h - 1$, each fixed tuple $\mathbf{i} = (i_0, \dots, i_l)$ with $0 \le i_0 < \cdots < i_l \le n - r$ and $i_s - i_{s-1} \ge r + G$, and each $t \in \{0, \dots, l\}$, define the event
\[
  \mathcal{B}(\mathbf{i}; t) := \Bigl\{U_n[i_0,i_0+r) = \cdots = U_n[i_l,i_l+r) \ \text{and}\ (Y^{(1)}, \dots, Y^{(l)}) \in \mathcal{C}_t(Y^{(0)})\Bigr\},
\]
where for any $y^{(0)} \in \G_m$,
\[
  \mathcal{C}_t(y^{(0)}) := \Bigl\{(y^{(1)}, \dots, y^{(l)}) \in \G_m^l : \forall (p,a),\ \exists s \in \{0,\dots,l\} \setminus \{t\},\ y^{(s)}_{p,a} = y^{(t)}_{p,a}\Bigr\}.
\]
Notice that $\mathcal{B}(\mathbf{i}; t)$ imposes \emph{no} condition excluding occurrences outside $\mathbf{i}$, while $\mathcal{E}_{\mathrm{iso}} \subseteq \bigcup_{l=1}^{h-1} \bigcup_{\mathbf{i}} \bigcup_{t=0}^l \mathcal{B}(\mathbf{i}; t)$.

Fix $l$, $\mathbf{i}$, and $t$, and condition sequentially along $\mathcal{F}_{i_0+r} \subseteq \mathcal{F}_{i_1} \subseteq \mathcal{F}_{i_1+r} \subseteq \cdots \subseteq \mathcal{F}_{i_l+r}$. Both $Y^{(0)}$ and $W_0 := U_n[i_0,i_0+r)$ are $\mathcal{F}_{i_0+r}$-measurable. For each $1 \le s \le l$ and any prescribed vector $y^{(s)} \in \G_m$, the intervening gap $X_{i_{s-1}+r}, \dots, X_{i_s-1}$ has length $g_s = i_s - (i_{s-1} + r) \ge G = L(m)^5$ and starts from the $\mathcal{F}_{i_{s-1}+r}$-measurable state vector reached at $i_{s-1}+r$. By Lemma~\ref{lem:mix} at time $t_0 = i_{s-1} + r$, $\PP(Y^{(s)} = y^{(s)} \mid \mathcal{F}_{i_{s-1}+r}) \le 2/|\G_m|$, while $Y^{(s)}$ is $\mathcal{F}_{i_s}$-measurable and Lemma~\ref{lem:cycle-erasure}(1) gives $\PP(U_n[i_s,i_s+r) = W_0 \mid \mathcal{F}_{i_s}) \le A\rho^r$. By the tower property,
\[
  \PP\bigl(Y^{(s)} = y^{(s)} \text{ and } U_n[i_s,i_s+r) = W_0 \;\big|\; \mathcal{F}_{i_{s-1}+r}\bigr)
  \le \frac{2A\rho^r}{|\G_m|}.
\]
Multiplying by backward induction from $s = l$ to $s = 1$ shows that for every fixed list $(y^{(1)}, \dots, y^{(l)}) \in \G_m^l$,
\begin{multline*}
  \PP\bigl((Y^{(1)},\dots,Y^{(l)}) = (y^{(1)},\dots,y^{(l)}) \\
  \text{and } \forall s \in [1,l],\ U_n[i_s,i_s+r) = W_0 \;\big|\; \mathcal{F}_{i_0+r}\bigr)
  \le \Bigl(\frac{2A\rho^r}{|\G_m|}\Bigr)^l.
\end{multline*}
Summing this pointwise upper bound over all $(y^{(1)}, \dots, y^{(l)}) \in \mathcal{C}_t(Y^{(0)})$ gives
\begin{equation}\label{eq:comparison-step}
  \PP\bigl(\mathcal{B}(\mathbf{i}; t) \;\big|\; \mathcal{F}_{i_0+r}\bigr)
  \le (2A\rho^r)^l \, \frac{|\mathcal{C}_t(Y^{(0)})|}{|\G_m|^l}.
\end{equation}

The ratio $|\mathcal{C}_t(y^{(0)})|/|\G_m|^l$ is the probability of coordinatewise collision under the comparison measure on $\G_m^l$ in which $\widetilde{Y}^{(0)} := y^{(0)}$ is deterministic and $\widetilde{Y}^{(1)}, \dots, \widetilde{Y}^{(l)}$ are independent and uniformly distributed on $\G_m = \prod_{p \in \mathcal{P}_m} \FF_p^{\,p-1}$. Under this uniform product measure, the $d_m$ coordinates $(p,a)$ are mutually independent. In a single coordinate $(p,a)$ over $\FF_p$:
\begin{itemize}
  \item if $t = 0$, then $\widetilde{Y}^{(1)}_{p,a}, \dots, \widetilde{Y}^{(l)}_{p,a}$ are i.i.d.\ uniform on $\FF_p$, so each avoids $y^{(0)}_{p,a}$ independently with probability $1 - 1/p$;
  \item if $1 \le t \le l$, conditioning first on $\widetilde{Y}^{(t)}_{p,a}$ (which equals $y^{(0)}_{p,a}$ with probability $1/p$ and avoids it with probability $1 - 1/p$), the remaining $l - 1$ independent uniform variables $\widetilde{Y}^{(s)}_{p,a}$ ($s \in \{1,\dots,l\} \setminus \{t\}$) avoid $\widetilde{Y}^{(t)}_{p,a}$ with conditional probability $(1 - 1/p)^{l-1}$.
\end{itemize}
In every case $0 \le t \le l$, the single-coordinate collision probability equals $1 - (1 - 1/p)^l \le l/p < 16l/m$ (as $p > m/16$ for $p \in \mathcal{P}_m$). Multiplying across the $d_m$ independent coordinates of $\G_m$ yields $|\mathcal{C}_t(y^{(0)})|/|\G_m|^l \le (16l/m)^{d_m}$. Substituting into~\eqref{eq:comparison-step}, taking expectations, and summing over at most $\binom{n-r+1}{l+1} \le n^{l+1}$ well-spaced tuples $\mathbf{i}$ and $l + 1$ target indices $t$ bounds $\PP(\mathcal{E}_{\mathrm{iso}})$ by the final sum in~\eqref{eq:finite-tail}.
\end{proof}

We next establish the lower bound from unary run insertion and the corresponding run-length tail estimate.

\begin{lemma}[Unary run lower bound and run-length concentration]\label{lem:unary}
Let $|\A| \ge 2$ and $n \ge 1$.
\begin{enumerate}
  \item If $u \in \A^n$ contains a constant run $s^t$ of length $t \ge 1$ for some $s \in \A$, then for every gap $d \ge 1$ divisible by $L(t+1)$, inserting $d$ copies of $s$ into that run produces a rival $v \in \A^{n+d}$ such that $\sep(u,v) \ge t + 2$; in particular, $\Dinf(u) \ge E_{L(t+1)}(u) \ge t + 2$.
  \item Under Definition~\ref{def:markov-source} with self-loop $P_{ss} = \rho \in (0,1)$, let $R_n$ denote the maximum length of a contiguous run of $s$ in $U_n$, taking $R_n=0$ when $s$ is absent. There exist constants $c > 0$ and $b_0 \in \ZZ_{\ge 1}$, depending only on $P$, such that for all $n \ge 4b_0$ and all integers $1 \le t \le n/4$,
  \begin{equation}\label{eq:markov-run-tail}
    \PP\bigl\{R_n < t\bigr\} \le \exp(-c n \rho^t).
  \end{equation}
  For independent fair bits on $\{0,1\}$ and $s = 0$, for every $n \ge 1$ and $t \ge 1$ one has the explicit bound
  \begin{equation}\label{eq:fair-run-tail}
    \PP\bigl\{R_n < t\bigr\} \le \exp\bigl(-\lfloor n/(2t)\rfloor\,t\,2^{-t-1}\bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $u = \alpha s^t \beta$ with $\alpha, \beta \in \A^*$, put $k := t + 1 \ge 2$, and set $v := \alpha s^{t+d} \beta \in \A^{n+d}$, where $L(k) \mid d$. Let $M = (Q, \A, \delta, q_*, F)$ be any complete DFA with $|Q| \le k$, and set $q := \hat{\delta}(q_*, \alpha) \in Q$. By the pigeonhole principle, among the $k + 1$ states $q_m := \hat{\delta}(q, s^m)$ ($0 \le m \le k$), two coincide: $q_a = q_b$ for some $0 \le a < b \le k$. The unary sequence $(q_m)_{m \ge a}$ is therefore periodic with period $b - a \in \{1, \dots, k\}$ dividing $L(k)$ (compare \cite[Theorem~6, pp.~150--151]{DESW2011}). Because $t = k - 1 \ge a$ and $(b - a) \mid L(k) \mid d$, we have $q_{t+d} = q_t$, whence
\[
  \hat{\delta}(q_*, v) = \hat{\delta}(q_{t+d}, \beta) = \hat{\delta}(q_t, \beta) = \hat{\delta}(q_*, u).
\]
Hence no DFA of at most $t+1$ states separates $u$ and $v$, so $\sep(u,v) \ge t + 2$.

(2) For fair bits on $\{0,1\}$, divide $U_n$ into $M := \lfloor n/(2t)\rfloor$ disjoint blocks of length $2t$ (if $M = 0$, \eqref{eq:fair-run-tail} reads $\PP\{R_n < t\} \le 1$). Inside a block $Y_0 \cdots Y_{2t-1}$ of length $2t$, the $t$ events $\mathcal{A}_a := \{Y_a \cdots Y_{a+t} = 10^t\}$ ($0 \le a \le t-1$) are pairwise disjoint: if $0 \le a < a' \le t-1$, then $a + 1 \le a' \le a + t$, so $\mathcal{A}_a$ forces $Y_{a'} = 0$ whereas $\mathcal{A}_{a'}$ forces $Y_{a'} = 1$. Each $\mathcal{A}_a$ has probability $2^{-t-1}$, so each block contains $0^t$ with probability at least $t 2^{-t-1}$; independence across blocks and $1 - u \le e^{-u}$ yield~\eqref{eq:fair-run-tail}.

For a general admissible Markov source, irreducibility on $|\A| \ge 2$ yields a letter $z \in \A \setminus \{s\}$ with $P_{zs} > 0$ (take the last step into $s$ along a shortest positive-probability walk from $\A \setminus \{s\}$ to $s$). Using the padded length-$h_0$ paths $\alpha_x$ and $\beta_y$ ($h_0 = |\A|$) from the proof of Lemma~\ref{lem:mix}, $(P^{2h_0})_{x,y} > 0$ for all $x, y \in \A$. Set $b_0 := 2h_0$, so $\delta_0 := \min_{x \in \A} (P^{b_0})_{x,z} > 0$; because $P$ is row-stochastic, $(P^m)_{x,z} = \sum_{w \in \A} (P^{m-b_0})_{x,w}(P^{b_0})_{w,z} \ge \delta_0$ for every $m \ge b_0$ and $x \in \A$.

Divide $U_n$ into $M := \lfloor n/(b_0 + 2t)\rfloor$ disjoint blocks of length $b_0 + 2t$. Let the $r$-th block ($0 \le r < M$) start at index $i_r := r(b_0 + 2t)$, and define $\mathcal{G}_0 := \sigma(X_0)$ and $\mathcal{G}_r := \mathcal{F}_{i_r}$ for $r \ge 1$. For $0 \le a \le t - 1$, let $\mathcal{A}_{r,a}$ be the event that $U_n[i_r + b_0 + a,\, i_r + b_0 + a + t + 1) = z s^t$ (note $b_0 + a + t + 1 \le b_0 + 2t$, so this slice lies inside block $r$). Just as for $10^t$, $z \neq s$ makes $\mathcal{A}_{r,0}, \dots, \mathcal{A}_{r,t-1}$ pairwise disjoint. Given $\mathcal{G}_r$, the letter $X_{i_r + b_0 + a}$ lies $b_0 + a \ge b_0$ transitions after $X_0$ (when $r = 0$) or $b_0 + a + 1 > b_0$ transitions after $X_{i_r - 1}$ (when $r \ge 1$), so $\PP(X_{i_r + b_0 + a} = z \mid \mathcal{G}_r) \ge \delta_0$, and multiplying by $P_{zs} P_{ss}^{t-1} = (P_{zs}/\rho)\rho^t$ gives $\PP(\mathcal{A}_{r,a} \mid \mathcal{G}_r) \ge c_0 \rho^t$ with $c_0 := \delta_0 P_{zs}/\rho > 0$. Therefore block $r$ fails to contain $s^t$ with conditional probability at most $1 - t c_0 \rho^t \le \exp(-t c_0 \rho^t)$ given $\mathcal{G}_r$. Iterating across $r = M-1, \dots, 0$ gives $\PP\{R_n < t\} \le \exp(-M t c_0 \rho^t)$. When $n \ge 4b_0$ and $1 \le t \le n/4$, we have $b_0 + 2t \le \frac{3}{4}n < n$ (so $M \ge 1$, hence $M \ge \frac{n}{2(b_0+2t)}$) and $b_0 + 2t \le (b_0 + 2)t$, giving $M t \ge \frac{n}{2(b_0+2)}$ and proving~\eqref{eq:markov-run-tail} with $c := c_0/(2b_0 + 4) > 0$.
\end{proof}

\begin{remark}[Freely reduced rivals in rank $d \ge 2$]\leavevmode\label{rem:reduced-rivals}
When $U_n$ is a uniformly random freely reduced word of length $n$ in $F_d$ ($d \ge 2$) on $\A = \{x_1^{\pm 1}, \dots, x_d^{\pm 1}\}$, inserting $L(t+1)$ additional copies of a generator $s$ into an existing nonempty run $s^t$ inside $u = \alpha s^t \beta$ creates no adjacent inverse pair $x_i x_i^{-1}$ or $x_i^{-1} x_i$, because $\alpha$ does not end in $s^{-1}$ and $\beta$ does not begin with $s^{-1}$. Thus the hard rival $v$ in Lemma~\ref{lem:unary}(1) is itself freely reduced, so the maximum over distinct freely reduced rivals lies between $R_n+2$ (using the trivial two-state lower bound if $R_n=0$) and $\Dinf(U_n)$. The tail estimates below use just these bounds, and the almost-sure limit follows by squeezing between the same quantities at scale $\log_{2d-1}n$. Notice, however, that finite-state tests on positive strings over $\A^*$ are not invariant under free-group reduction or Andrews--Curtis moves.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We begin with the uniform upper tail~\eqref{eq:uniform-tail}. Fix $B := 15$, and for $n \ge 16$ set
\[
  m = m(n) := \lceil B w_n \rceil, \qquad h = h(n) := \bigl\lfloor m / \sqrt{\ln m} \bigr\rfloor.
\]
As $n \to \infty$, $w_n \to \infty$, so $m \ge m_0$ (with $m_0 \ge 257$ from Lemma~\ref{lem:mix}) and $h \ge 2$ for all sufficiently large $n$. Moreover, $\ln m = \frac{1}{2}\ln\ln n + O(\ln\ln\ln n)$ and $\ln\ln m = \ln\ln\ln n + O(1)$, whence
\begin{align*}
  \frac{m(h-1)}{\ln n} &\sim \frac{\sqrt{2}\,B^2 \sqrt{\ln\ln n}}{\ln\ln\ln n} \longrightarrow \infty,\\
  \ln\Bigl(\frac{m}{16h}\Bigr) &= \frac{1}{2}\ln\ln m - \ln 16 + o(1) = \frac{1}{2}\ln\ln\ln n + O(1).
\end{align*}
Applying Lemma~\ref{lem:lcm-bounds}(2) ($d_m \ge m^2/(48\ln m)$) gives
\begin{align*}
  d_m \ln\Bigl(\frac{m}{16h}\Bigr)
  &\ge \frac{B^2 (\ln n\,\ln\ln n / \ln\ln\ln n)}{48 \bigl(\frac{1}{2}\ln\ln n + O(\ln\ln\ln n)\bigr)} \Bigl(\frac{1}{2}\ln\ln\ln n + O(1)\Bigr) \\
  &= \frac{B^2}{48}(1 + o(1))\ln n.
\end{align*}
Since $B^2/48 = 225/48 > 4 > 3$, there exists $n_0 \ge \max(16, 4b_0)$ (depending only on $P$) such that for all $n \ge n_0$, one has $m \ge m_0$, $2e^{-m} \le 1/2$, $n e^{-m(h-1)} \le 1$, and $(16h/m)^{d_m} \le n^{-3}$.

Now let $n \ge n_0$ and $k \ge 1$. If $k \ge n + 2$, then $\PP\{\Dinf(U_n) > k\} = 0$ by Proposition~\ref{prop:universal-recognizer}, so~\eqref{eq:uniform-tail} holds trivially. Assume $1 \le k \le n + 1$, put $r := k - m - 1$, and set $x := n A \rho^r = n A \rho^{-m-1} \rho^k$. If $r < 1$, then $k \le m+1$ and $x\ge nA> e^{-m}$. In the entire range $x>e^{-m}$ we have
\[
  n\rho^k > A^{-1}\rho^{m+1}e^{-m} = \exp\bigl(-B(1+\ln(1/\rho))w_n - O_P(1)\bigr),
\]
so any sufficiently large $C_1$ depending only on $P$ makes the right-hand side of~\eqref{eq:uniform-tail} at least $1 \ge \PP\{\Dinf(U_n) > k\}$. Otherwise $1 \le r \le n$ and $x \le e^{-m}$, so Proposition~\ref{prop:finite-tail} applies. Using $n x^h \le x \cdot n e^{-m(h-1)} \le x$, $(16l/m)^{d_m} \le (16h/m)^{d_m} \le n^{-3}$ for $1 \le l \le h-1$, and $2x \le 2e^{-m} \le 1/2$, we bound the geometric series in~\eqref{eq:finite-tail} by
\[
  n \sum_{l=1}^{h-1} (l+1)(2x)^l \Bigl(\frac{16l}{m}\Bigr)^{d_m}
  \le 2x n^{-2} \sum_{l=1}^{\infty} (l+1)2^{-(l-1)} = 12 n^{-2} x \le x.
\]
Since $G = L(m)^5 \le 4^{5m}$ by~\eqref{eq:lcm-sandwich} and $r < k$,~\eqref{eq:finite-tail} yields
\begin{align*}
  \PP\bigl\{\Dinf(U_n) > k\bigr\}
  &\le (k + 4^{5m} + 2) x \\
  &\le (k+1)(4^{5m} + 2) A \rho^{-m-1} n \rho^k
  \le n \rho^k (k+1) \exp(C_1 w_n)
\end{align*}
after increasing $C_1$ if necessary, since $m\le B w_n+1$. This proves~\eqref{eq:uniform-tail}.

For~\eqref{eq:tail-exponent}, fix $a > 1$ and put $k_n := \lfloor a\lambda_n \rfloor$. Because $\Dinf(U_n)$ is integer-valued, $\{\Dinf(U_n) > a\lambda_n\} = \{\Dinf(U_n) > k_n\}$. By~\eqref{eq:uniform-tail} and $\rho^{\lambda_n} = n^{-1}$,
\begin{align*}
  \PP\bigl\{\Dinf(U_n) > k_n\bigr\}
  &\le n \rho^{a\lambda_n - 1} (k_n + 1)\exp(C_1 w_n) \\
  &= \rho^{-1} n^{1-a} (k_n + 1)\exp(C_1 w_n) = n^{1 - a + o(1)},
\end{align*}
since $\ln(k_n + 1) + C_1 w_n = O(w_n) = o(\ln n)$. In the reverse direction, for large $n$ we have $2 \le k_n \le n/4$. For any integer $k_n$ in this range, applying Lemma~\ref{lem:unary} with $t = k_n - 1$ ensures that $R_n \ge k_n - 1$ implies $\Dinf(U_n) \ge k_n + 1 > k_n$, so
\begin{equation}\label{eq:lower-tail-k}
  \PP\bigl\{\Dinf(U_n) > k_n\bigr\} \ge \PP\bigl\{R_n \ge k_n - 1\bigr\} \ge 1 - \exp(-c n \rho^{k_n - 1}).
\end{equation}
Because $a > 1$, $n\rho^{k_n - 1} \le \rho^{-2} n^{1-a} \to 0$, and $1 - e^{-u} \ge u/2$ for $0 \le u \le 1$ gives $\PP\{\Dinf(U_n) > k_n\} \ge \frac{c}{2} n \rho^{a\lambda_n - 1} = \frac{c}{2\rho} n^{1-a} = n^{1-a+o(1)}$, proving~\eqref{eq:tail-exponent}.

For the polynomial-confidence threshold~\eqref{eq:poly-confidence}, fix $C > 0$. Setting $k_+ := \lceil (1+C)\lambda_n + K_C w_n \rceil$ in~\eqref{eq:uniform-tail} gives
\[
  \PP\bigl\{\Dinf(U_n) > k_+\bigr\} \le n^{-C}(k_+ + 1)\exp\bigl((C_1 - K_C \ln(1/\rho))w_n\bigr) \le n^{-C}
\]
once $K_C > (C_1 + 1)/\ln(1/\rho)$ and $n$ is large, as $\ln(k_+ + 1) = O(\ln\ln n) = o(w_n)$. Conversely, setting $k_- := \lfloor (1+C)\lambda_n - K_C' \rfloor$ with $\rho^{-K_C'} > 2/c$ gives $c n \rho^{k_- - 1} \ge c \rho^{-K_C'} n^{-C} > 2 n^{-C}$, so~\eqref{eq:lower-tail-k} yields $\PP\{\Dinf(U_n) > k_-\} \ge \min(1 - e^{-1}, \frac{c}{2}\rho^{-K_C'} n^{-C}) > n^{-C}$ for large $n$, proving~\eqref{eq:poly-confidence}.

Next we bound $\EE|\Dinf(U_n) - \lambda_n|$. Choose $K > (C_1 + 1)/\ln(1/\rho)$ and set $k_0 := \lceil \lambda_n + K w_n \rceil$. Summing~\eqref{eq:uniform-tail} for $k = k_0 + j$ ($j \ge 0$) gives
\begin{align*}
  \sum_{k \ge k_0} \PP\bigl\{\Dinf(U_n) > k\bigr\}
  &\le \exp\bigl((C_1 - K\ln(1/\rho))w_n\bigr) \sum_{j=0}^{\infty} \rho^j (k_0 + 1 + j) \\
  &= O(\ln n)\exp(-w_n) = o(1),
\end{align*}
whence $\EE[(\Dinf(U_n) - \lambda_n)_+] \le (k_0 - \lambda_n) + \sum_{k \ge k_0} \PP\{\Dinf(U_n) > k\} = O(w_n)$. Below $\lambda_n$, for every integer $1 \le t \le \lfloor \lambda_n \rfloor$ ($\le n/4$ for large $n$), Lemma~\ref{lem:unary} gives $\PP\{\Dinf(U_n) \le t + 1\} \le \PP\{R_n < t\} \le \exp(-c n \rho^t) = \exp(-c\rho^{t - \lambda_n})$. Since $R_n+2\le\Dinf(U_n)$ even when $R_n=0$, summing the run estimate with $t=\lfloor\lambda_n\rfloor-j$ gives
\begin{align*}
  \EE[(\lambda_n-\Dinf(U_n))_+] &\le \EE[(\lambda_n-R_n)_+] \\
  &\le 1+\sum_{j=0}^{\lfloor\lambda_n\rfloor-1}\exp(-c\rho^{-j}) \\
  &\le 1+\sum_{j=0}^\infty\exp(-c\rho^{-j})=O(1).
\end{align*}
For the positive deviation of $R_n$ use $R_n\le\Dinf(U_n)$. Thus $\EE|\Dinf(U_n)-\lambda_n|=O(w_n)$ and $\EE|R_n-\lambda_n|=O(w_n)$.

Finally, for almost-sure convergence along $U_n = X_0 \cdots X_{n-1}$, consider the dyadic subsequence $n_j := 2^j$ ($j \ge 1$) and fix $0 < \varepsilon < 1$. By~\eqref{eq:tail-exponent} with $a = 1 + \varepsilon$, $\PP\{\Dinf(U_{n_j}) > (1+\varepsilon)\lambda_{n_j}\} = 2^{-(\varepsilon + o(1))j}$, which is summable over $j \ge 1$. By Lemma~\ref{lem:unary} at $t_j := \lceil (1-\varepsilon)\lambda_{n_j} \rceil$, $\PP\{R_{n_j} < (1-\varepsilon)\lambda_{n_j}\} \le \exp(-c\rho\,2^{\varepsilon j})$, which is likewise summable over $j \ge 1$. Applying the Borel--Cantelli lemma for a countable sequence of $\varepsilon$ decreasing to zero gives almost surely $\lim_{j \to \infty} \Dinf(U_{n_j})/\lambda_{n_j} = \lim_{j \to \infty} R_{n_j}/\lambda_{n_j} = 1$. Since $U_n$ is a prefix of $U_{n+1}$, Lemma~\ref{lem:monotone} gives $\Dinf(U_{n_j}) \le \Dinf(U_n) \le \Dinf(U_{n_{j+1}})$ and $R_{n_j} \le R_n \le R_{n_{j+1}}$ for all $n_j \le n < n_{j+1}$, while $\lambda_{n_{j+1}}/\lambda_{n_j} = (j+1)/j \to 1$. Squeezing $n$ between $n_j$ and $n_{j+1}$ gives $\Dinf(U_n)/\lambda_n \to 1$ (and $R_n/\lambda_n \to 1$) almost surely.
\end{proof}

\section{Positive length-gap thresholds, rare-event cutoffs, and equal-length limits}\label{sec:lengths}

We now prove Theorem~\ref{thm:gap-profile}, detailing both the deterministic divisibility structure of positive length gaps and the rare-event phase transition at $B_n = L(\lfloor a\lambda_n \rfloor)$, and then prove Proposition~\ref{prop:equal-length} on equal-length competitors.

\begin{proof}[Proof of Theorem~\ref{thm:gap-profile}]
(1) Fix $u \in \A^n$ containing a constant run $s^t$ ($t \ge 0$) and let $d \ge 1$. By definition of $j = j(d) = \min\{i \ge 2 : i \nmid d\}$, we have $|u| + d \not\equiv |u| \pmod j$. A $j$-state cyclic counter on $\{0, \dots, j-1\}$ advancing $q \mapsto (q + 1) \bmod j$ on every letter of $\A$, with initial state $0$ and accepting set $\{n \bmod j\}$, accepts $u$ and rejects every $v \in \A^{n+d}$ (compare \cite[Proposition~1, p.~148]{DESW2011}). Hence $E_d(u) \le j(d)$, and since $E_d(u) \le \Dinf(u)$ trivially, $E_d(u) \le \min\{\Dinf(u), j(d)\}$.

For the lower bound in~\eqref{eq:ed-sandwich}, set $k := \min\{t + 1, j(d) - 1\} \ge 1$. Every integer $1 \le i \le k$ satisfies $i < j(d)$, so $i \mid d$, and hence $L(k) \mid d$. If $k = 1$, then $E_d(u) \ge 2 = k + 1$ holds for every $u \in \A^n$ without using a run; if $k \ge 2$, then $t \ge k - 1 \ge 1$ and Lemma~\ref{lem:unary}(1) applied to a subrun of length $k-1$ constructs $v \in \A^{n+d}$ with $\sep(u,v) \ge k + 1$ (since $q_m$ enters a cycle of period dividing $L(k)$ after $k - 1 \le t$ steps). Thus $E_d(u) \ge k + 1 = \min\{t + 2, j(d)\}$, proving~\eqref{eq:ed-sandwich}.

To deduce~\eqref{eq:dplus-sandwich} for any budget $B \ge 1$, observe that $\max_{1 \le d \le B} j(d) = H(B)$: for every $1 \le d \le B$ we have $d < L(H(B))$, so some $2 \le i \le H(B)$ fails to divide $d$, giving $j(d) \le H(B)$; conversely, $d_* := L(H(B) - 1)$ satisfies $1 \le d_* \le B$ and is divisible by every $1 \le i \le H(B) - 1$, giving $j(d_*) \ge H(B)$. Taking the maximum of~\eqref{eq:ed-sandwich} over $1 \le d \le B$ yields~\eqref{eq:dplus-sandwich}. Finally, for $1 \le k \le t + 1$,~\eqref{eq:ed-sandwich} gives $E_d(u) > k \iff j(d) \ge k + 1 \iff L(k) \mid d$ (compare the nonuniform semigroup-identity analysis of \cite[proof of Proposition~4, p.~5]{BKSS2017}); the least positive multiple of $L(k)$ is $L(k)$, so $\Dplus(u;B) > k \iff B \ge L(k)$.

(2) Under Definition~\ref{def:markov-source}, apply~\eqref{eq:dplus-sandwich} with $t = R_n$, the longest run of $s$ in $U_n$:
\[
  \min\{R_n + 2, H(B)\} \le \Dplus(U_n; B) \le \min\{\Dinf(U_n), H(B)\} \qquad (\forall B \ge 1).
\]
Because $y \mapsto \min\{y, H(B)\}$ is $1$-Lipschitz on $\RR$ for every $B$, we have uniformly in $B \ge 1$ that
\[
  \bigl|\Dplus(U_n; B) - \min\{H(B), \lambda_n\}\bigr|
  \le \bigl|(R_n + 2) - \lambda_n\bigr| + \bigl|\Dinf(U_n) - \lambda_n\bigr|.
\]
In the proof of Theorem~\ref{thm:main} we established $\EE|R_n - \lambda_n| = O(w_n)$, $\EE|\Dinf(U_n) - \lambda_n| = O(w_n)$, $R_n/\lambda_n \to 1$ almost surely, and $\Dinf(U_n)/\lambda_n \to 1$ almost surely; both assertions of~\eqref{eq:uniform-profile} follow immediately.

For a polynomial allowance $B_n = \lfloor n^\delta \rfloor$ ($\delta > 0$), the prime number theorem in the form $\sum_{p\le j}\ln p\sim j$ \cite[step~(VI), p.~707]{Zagier1997} gives $\ln L(j)\sim j$. Indeed, only primes $p\le\sqrt j$ contribute higher powers, and the extra contribution is at most $\sqrt j\ln j=o(j)$. Inverting this nondecreasing relation along $L(H(B) - 1) \le B < L(H(B))$ gives $H(B) = (1 + o(1))\ln B$ as $B \to \infty$, so $H(\lfloor n^\delta \rfloor)/\lambda_n \to \delta\ln(1/\rho)$ and~\eqref{eq:uniform-profile} yields $\Dplus(U_n;\lfloor n^\delta \rfloor)/\lambda_n \to \min\{\delta\ln(1/\rho), 1\}$ almost surely and in $L^1$. When $0 < \delta < 1/\ln(1/\rho)$, put $\varepsilon := \frac{1}{2}(1 - \delta\ln(1/\rho)) > 0$; for all sufficiently large $n$, $H(\lfloor n^\delta \rfloor) \le (1 - \varepsilon)\lambda_n$. Whenever $R_n + 2 \ge \lceil (1 - \varepsilon)\lambda_n \rceil$,~\eqref{eq:dplus-sandwich} forces $\min\{R_n + 2, H(B)\} = H(B) = \min\{\Dinf(U_n), H(B)\}$, hence $\Dplus(U_n; B) = H(B)$ simultaneously for all $1 \le B \le \lfloor n^\delta \rfloor$. By Lemma~\ref{lem:unary}(2) at $t_n = \lceil (1-\varepsilon)\lambda_n \rceil - 2$, this holds outside probability at most $\exp(-c n \rho^{t_n}) \le \exp(-c n^\varepsilon)$, proving Part~(2) with any $0 < c_\delta < \varepsilon$.

(3) Fix $a > 1$ and set $k_n = \lfloor a\lambda_n \rfloor$. Because $\Dplus(U_n; B_n)$ is an integer, $\{\Dplus(U_n; B_n) > a\lambda_n\} = \{\Dplus(U_n; B_n) > k_n\}$.
\begin{itemize}
  \item If $B_n < L(k_n)$ (note $L(0) = L(1) = 1 \le B_n$, so this automatically requires $k_n \ge 2$), then $H(B_n) = \min\{j \ge 2 : L(j) > B_n\} \le k_n$. By~\eqref{eq:dplus-sandwich}, $\Dplus(u; B_n) \le H(B_n) \le k_n$ for \emph{every} word $u \in \A^n$, so $\PP\{\Dplus(U_n; B_n) > k_n\} = 0$ deterministically.
  \item Along any subsequence of $n$ satisfying $B_n \ge L(k_n)$, we have $\Dplus(U_n; B_n) \le \Dinf(U_n)$, so Theorem~\ref{thm:main}(2) gives the upper bound $\PP\{\Dplus(U_n; B_n) > k_n\} \le \PP\{\Dinf(U_n) > k_n\} = n^{1 - a + o(1)}$. Conversely, for large $n$ along that subsequence, $2 \le k_n \le n/4$ and the gap $d_n := L(k_n)$ satisfies $1 \le d_n \le B_n$ and $j(d_n) \ge k_n + 1$. On the event $\{R_n \ge k_n - 1\}$,~\eqref{eq:ed-sandwich} gives $\Dplus(U_n; B_n) \ge E_{d_n}(U_n) \ge \min\{(k_n - 1) + 2, j(d_n)\} = k_n + 1 > k_n$. By Lemma~\ref{lem:unary}(2) (as in~\eqref{eq:lower-tail-k}), $\PP\{R_n \ge k_n - 1\} \ge 1 - \exp(-c n \rho^{k_n - 1}) = \Theta(n^{1-a}) = n^{1 - a + o(1)}$.
\end{itemize}
This establishes~\eqref{eq:gap-cutoff}. When $B_n = \lfloor n^\delta \rfloor$ ($\delta > 0$), $\ln L(k_n) = (1 + o(1))k_n = \bigl(a/\ln(1/\rho) + o(1)\bigr)\ln n$ while $\ln B_n = (\delta + o(1))\ln n$, so $B_n < L(k_n)$ holds eventually when $\delta < a/\ln(1/\rho)$ and $B_n \ge L(k_n)$ holds eventually when $\delta > a/\ln(1/\rho)$ (while at $\delta = a/\ln(1/\rho)$,~\eqref{eq:gap-cutoff} still applies on each of the two subsequences defined by $B_n<L(k_n)$ and $B_n\ge L(k_n)$).
\end{proof}

\begin{example}[Sharpness of the run preperiod $k-1$ and contrast with equal lengths]\label{ex:gap-sharpness}
Take $\A = \{0,1\}$ and budget $k = 4$, so $L(4) = 12$.
\begin{enumerate}
  \item For $u = 000$ ($n = 3$, run length $t = 3 = k - 1$), Theorem~\ref{thm:gap-profile}(1) shows that the smallest positive extra length admitting a rival defeating all $\le 4$-state DFAs is $d = 12$: $v = 0^{15}$ satisfies $\sep(0^3, 0^{15}) = 5$, while every gap $1 \le d \le 11$ is separated by a modular cycle of size $j(d) \le 4$. Yet every \emph{equal-length} rival $v' \in \{0,1\}^3 \setminus \{000\}$ contains at least one $1$ and is separated from $000$ by a $2$-state DFA recognizing $\{0,1\}^*1\{0,1\}^*$, so $\Deq(000) = 2$ whereas $\Dplus(000; 12) = 5$.
  \item Dropping the run length from $k - 1 = 3$ to $t = 2$ breaks indistinguishability at gap $L(4) = 12$: for $u' = 00$ and $v' = 0^{14}$, the $4$-state saturating chain on $\{0,1,2,3\}$ with unary transition $0 \mapsto 1 \mapsto 2 \mapsto 3 \mapsto 3$ from root $0$ reaches state $2$ on $0^2$ and state $3$ on $0^{14}$, giving $\sep(0^2, 0^{14}) \le 4$. Moreover, Proposition~\ref{prop:universal-recognizer} gives $\Dinf(00)\le4$, so no other rival can have cost above four either. Thus the preperiod hypothesis $t \ge k - 1$ in Theorem~\ref{thm:gap-profile}(1) cannot be weakened.
\end{enumerate}
\end{example}

\begin{remark}[Finite-$n$ binary bounds and mixed-length budgets]\label{rem:finite-binary-sandwich}
Combining Corollary~\ref{cor:one-state} and Lemma~\ref{lem:unary}(2) yields a completely non-asymptotic statement for fair binary strings $U_n \in \{0,1\}^n$: for all integers $1 \le t, r \le n$, with probability at least
\[
  1 - \binom{n-r+1}{2}2^{-r} - \exp\bigl(-\lfloor n/(2t)\rfloor\,t\,2^{-t-1}\bigr)
\]
one has $t+2\le\Dinf(U_n)\le r+2$ together with~\eqref{eq:ed-sandwich}--\eqref{eq:dplus-sandwich}, giving $\Dplus(U_n;B)=H(B)$ for all $1\le B<L(t+2)$. For fixed $C>0$ and large $n$ take
\[
  t=\lfloor\log_2 n-\log_2\ln n-\log_2(8(C+1))\rfloor,\qquad
  r=\lceil(C+3)\log_2 n\rceil .
\]
Since $\lfloor n/(2t)\rfloor\ge n/(4t)$, each failure term is at most $n^{-C-1}$. For $B=\lfloor n^\delta\rfloor$, $\delta>0$, we have $4^{H(B)-1}\ge L(H(B))>B$. Thus $\min(t+2,H(B))$ is at least a positive multiple of $\ln n$ depending only on $\delta$, and $r+2=O_C(\ln n)$. With probability at least $1-n^{-C}$ both $\Dplus(U_n;B)$ and $\Dle(U_n;n+B)$ lie between those bounds.

The zero branch of~\eqref{eq:gap-cutoff} concerns strictly longer rivals. The mixed maximum $\Dle(u;n+B)=\max\{\Dle(u),\Dplus(u;B)\}$ includes equal lengths, where a modular length test gives no information. When $L(k)\mid d$, one sufficient construction of a shorter rival of cost greater than $k$ deletes $d$ letters from a run of length at least $d+k-1$. Apply the insertion argument to the shorter word, or use the trivial lower bound if $k=1$. Such a run is unnecessary in general. For $k=2$, the words $(01)^3$ and $01$ differ in length by four and agree on every two-state transition table. Indeed the map of $01$ is constant or a permutation, so its cube equals itself.
\end{remark}

We conclude the mathematical proofs with Proposition~\ref{prop:equal-length}.

\begin{proof}[Proof of Proposition~\ref{prop:equal-length}]
Fix $n \ge 1$ and $k \ge 1$, and write $q = |\A| \ge 2$. For each $1 \le j \le k$, call a transition map $\delta \colon \{0, \dots, j-1\} \times \A \to \{0, \dots, j-1\}$ \emph{accessible from root $0$} if $\{\hat{\delta}(0,w) : w \in \A^*\} = \{0, \dots, j-1\}$. There are $j^{qj}$ transition maps on $\{0, \dots, j-1\}$ in total. Let the symmetric group $S_{j-1}$ of permutations $\pi$ of $\{0, \dots, j-1\}$ fixing $0$ act on accessible tables by $(\pi \cdot \delta)(s, a) := \pi(\delta(\pi^{-1}(s), a))$. If $\pi \cdot \delta = \delta$, induction on $|w|$ gives $\pi(\hat{\delta}(0,w)) = \hat{\delta}(\pi(0),w) = \hat{\delta}(0,w)$ for every $w \in \A^*$, so accessibility forces $\pi = \mathrm{id}$. Hence $S_{j-1}$ acts freely on accessible $j$-state tables (compare the exact enumeration of Bassino and Nicaud \cite[\S2.1 and Theorem~1, pp.~152--153]{BN2006}), and the number $N_q(j)$ of isomorphism classes of accessible $j$-state rooted transition tables satisfies $N_q(j) \le j^{qj}/(j-1)!$.

Select one representative table $T_\alpha = (\{0,\dots,j_\alpha-1\}, \A, \delta_\alpha, 0)$ from each isomorphism class $\alpha \in \mathcal{I}_k$ of size $1 \le j_\alpha \le k$, so $|\mathcal{I}_k| = \sum_{j=1}^k N_q(j) \le \sum_{j=1}^k j^{qj}/(j-1)! =: M_q(k)$, and define the endpoint signature map
\[
  \Sigma_k \colon \A^n \longrightarrow \prod_{\alpha \in \mathcal{I}_k} \{0, \dots, j_\alpha - 1\}, \qquad
  \Sigma_k(u) := \bigl(\hat{\delta}_\alpha(0,u)\bigr)_{\alpha \in \mathcal{I}_k}.
\]
Suppose $u, v \in \A^n$ satisfy $\Sigma_k(u) = \Sigma_k(v)$, and let $M = (Q, \A, \delta, q_0, F)$ be any complete DFA with $|Q| \le k$. Restricting $\delta$ to its accessible subset $Q_{\mathrm{acc}} := \{\hat{\delta}(q_0,w) : w \in \A^*\}$ of size $j = |Q_{\mathrm{acc}}| \in \{1,\dots,k\}$ does not alter $\hat{\delta}(q_0,w)$ on any word and yields an accessible rooted system isomorphic via a root-preserving bijection $\phi \colon Q_{\mathrm{acc}} \to \{0, \dots, j-1\}$ to some representative $T_\alpha$ ($\alpha \in \mathcal{I}_k$). Then $\phi(\hat{\delta}(q_0,u)) = \hat{\delta}_\alpha(0,u) = \hat{\delta}_\alpha(0,v) = \phi(\hat{\delta}(q_0,v))$, so $\hat{\delta}(q_0,u) = \hat{\delta}(q_0,v)$ and $M$ cannot separate $u$ and $v$.

Consequently, if $u \in \supp(U_n)$ satisfies $\Deq(u) \le k$ (or even if $\sep(u,v) \le k$ for every $v \in \supp(U_n) \setminus \{u\}$), no other word $v \in \supp(U_n) \setminus \{u\}$ can share $\Sigma_k(u)$. Thus $\Sigma_k$ is injective on $\mathcal{S}_k := \{u \in \supp(U_n) : \Deq(u) \le k\}$, giving
\[
  |\mathcal{S}_k| \le \prod_{\alpha \in \mathcal{I}_k} j_\alpha \le k^{|\mathcal{I}_k|} \le k^{M_q(k)}.
\]
By Lemma~\ref{lem:cycle-erasure}(1) at $t = 0$ and $r = n$, every $u \in \A^n$ has $\PP(U_n = u) \le A\rho^n$ (with $A = 1$ and $\rho = 1/2$ for fair bits), so $\PP\{\Deq(U_n) \le k\} \le |\mathcal{S}_k| A\rho^n \le A\rho^n k^{M_q(k)}$, proving~\eqref{eq:equal-count}.

Finally, integral comparison $\ln(j!) \ge \int_1^j \ln y\,dy = j\ln j - j + 1$ gives $(j-1)! = j!/j \ge j^{j-1}e^{-j}$ for $j \ge 1$, whence $j^{qj}/(j-1)! \le j^{(q-1)j + 1} e^j \le k^{(q-1)k + 1} e^k$ for $1 \le j \le k$ and
\[
  \ln\bigl(k^{M_q(k)}\bigr) = M_q(k)\ln k \le k^{(q-1)k + 2} e^k \ln k = \exp\bigl((q-1)k\ln k + O_q(k)\bigr).
\]
Fix $0 < \varepsilon < 1$ and set $k_n := \bigl\lfloor \frac{1-\varepsilon}{q-1}\frac{\ln n}{\ln\ln n}\bigr\rfloor$. For large $n$, $\ln k_n = \ln\ln n - \ln\ln\ln n + O_{q,\varepsilon}(1)$, so $(q-1)k_n\ln k_n + O_q(k_n) \le (1-\varepsilon)\ln n$ and $M_q(k_n)\ln k_n \le n^{1-\varepsilon}$. Substituting into~\eqref{eq:equal-count} gives $\PP\{\Deq(U_n) \le k_n\} \le A\exp(-n\ln(1/\rho) + n^{1-\varepsilon}) \le \exp(-c_\varepsilon n)$ for $0 < c_\varepsilon < \ln(1/\rho)$, proving~\eqref{eq:equal-lower}; summability of $\exp(-c_\varepsilon n)$ gives the almost-sure statement via Borel--Cantelli.
\end{proof}

\begin{remark}[Structural barriers to a matching equal-length lower bound]\label{rem:equal-length-barrier}
The following observations explain the factor of order $\ln\ln n$ between our upper and lower estimates for $\Deq(U_n)$ and $\Dle(U_n)$.
\begin{enumerate}
  \item \emph{No donor run for equal-length period transfer.} The classical equal-length lower-bound pair $0^{k-1}1^{k-1+L(k)}$ versus $0^{k-1+L(k)}1^{k-1}$ of \cite[Theorem~6, pp.~150--151]{DESW2011} preserves total length by deleting $L(k)$ copies from one run and inserting $L(k)$ copies into another. Doing so inside $U_n$ at $k \asymp \ln n$ would require a donor run of length at least $L(k) + k - 1 = n^{\Theta(1)}$, whereas Lemma~\ref{lem:cycle-erasure}(1) and a union bound over $n|\A|$ placements show that the longest constant run in $U_n$ is $O(\ln n)$ with high probability.
  \item \emph{Worst-case pairs.} Xu and Regan \cite[Theorem~1.1, p.~1]{XR2026} report equal-length binary pairs requiring $\exp(c\sqrt{\log n})$ states. Under the fair binary law, Theorem~\ref{thm:main}(2) bounds the probability of $\Deq(U_n)>a\log_2 n$ by $n^{1-a+o(1)}$ for every fixed $a>1$. Thus the proportion of words with a rival at the reported worst-case scale is smaller than any fixed inverse power of $n$ eventually.
  \item \emph{Size of the signature space.} There are at least $k^k$ nonisomorphic accessible rooted binary tables of size $k$. Fix the first letter to act by a $k$-cycle starting at the root and vary the other map arbitrarily. Any rooted isomorphism would fix the entire cycle pointwise. Thus the raw signature space alone already has at least $k^{k^k}$ points, more than $2^n$ for $k\ge(1+\varepsilon)\ln n/\ln\ln n$ and large $n$. Improving this counting argument requires information about the signatures actually realized. See Bassino and Nicaud \cite[\S4, Theorems~2--3, pp.~155--157]{BN2006} for much finer enumeration, taking account of the choice of final states.
\end{enumerate}
\end{remark}

\section{Verification, reproducibility, and scope boundaries}\label{sec:checks}

We summarize deterministic checks archived privately with the manuscript. The tests do not establish the asymptotic claims. In the following descriptions binary transition tables are rooted at state zero unless otherwise indicated.
\begin{enumerate}
  \item \emph{Prefix-guarded monitors and separation cases.} Exhaustive evaluation of the $(p+\ell)$-state transition tables $M_{\mathrm{end}}$ and $M_{\mathrm{any}}$ from Lemma~\ref{lem:guard} against direct prefix-trace semantics across all $p \in \{1,2\}$ transition tables, target states $q$, nonempty binary patterns of length $\ell \le 4$, absorption modes, and inputs of length at most~$7$ ($504{,}900$ checks, including overlapping self-matches such as $z = 010$ on $01010$ and non-invertible transitions). For the family consisting of the trivial labeller and all affine labellers $y\mapsto ay+x$ over primes $2,3$ with $a\ne0$, the $1{,}206$ isolated pairs $(u,r)$ ($1 \le |u| \le 7$, including $322$ cases with repeated length-$r$ factors) were tested against every rival $v \in \{0,1\}^{\le 8} \setminus \{u\}$ ($615{,}060$ separations spanning all three cases of Proposition~\ref{prop:isolate}). Negative mutation controls confirmed that unguarded matching, non-absorbing anywhere tests, vector-uniqueness without single-coordinate isolation, and dropped trailing incomplete blocks ($110$ versus $111$ at block size~$2$) all fail as predicted.
  \item \emph{Multi-prime characters and exact DP label densities.} Exhaustive verification over all dual vectors $c \in \G$ for prime pairs $\{2,3\}$ ($|\G| = 18$, period $2$) and $\{3,5\}$ ($|\G| = 5{,}625$, period $4$) that $\chi_c(v_j) \neq 1$ for at least one residue $j$ whenever $c \neq 0$, exact bit-by-bit density propagation through gap length $g = 160$ confirming $\max_z \PP(Y^{(g)} = z) \le 2/|\G|$ from $g = 10$ onward for $\{2,3\}$ and $g = 154$ onward for $\{3,5\}$, and an exact two-gap test. In this test the primes were $2,3$, coordinates ordered by $(p,a)$, the initial vector $(0,1,2)$, and the input $010\,X\,010\,Y\,010$ with $X,Y$ independent uniform 15-bit strings. Propagating counts by the two affine transitions gave $237407388$, $236260281$, $237407388$ collisions in the sense of $\mathcal C_t$ for $t=0,1,2$ respectively among $2^{30}$ choices. With the copies already prescribed the comparison is $4\cdot75/324$ for the conditional collision probability. To recover the joint bound~\eqref{eq:comparison-step} given the first copy, multiply by $2^{-6}$ for the two subsequent copies. These toy groups test the comparison mechanism outside the large-$m$ setting.
  \item \emph{Markov checks.} The test chains were i.i.d.\ bits of probabilities $(2/3,1/3)$, the two matrices
  \[
    \begin{pmatrix}3/4&1/4\\1&0\end{pmatrix},\qquad
    \begin{pmatrix}7/8&1/8&0\\0&0&1\\1&0&0\end{pmatrix},
  \]
  and the four-letter reduced-word chain. Exact rational checks covered cycles, occurrence overlaps and disjoint marked runs. Additional tests used each initial atom, length-nine words, $s=0$ and the bridge width $W=2|\A|+e$ from Lemma~\ref{lem:mix}, with excursions $010,010,0120,020$ respectively (inverse pairs $0,1$ and $2,3$ in the last chain). For all endpoint pairs the two bridges had the required conditional masses and differed in precisely one indicator digit.
  \item \emph{Unary preperiods, positive gaps, and accessible tables.} Exhaustive enumeration of all $\sum_{j=1}^k j \cdot j^j$ rooted unary maps for $k = 1, 2, 3, 4$ ($1{,}114$ distinct rooted maps of size at most~$4$, $1{,}214$ cumulative evaluations across $k \le 4$) checking for $1\le d\le3L(k)$ that indistinguishable gaps from length $k-1$ are precisely the multiples of $L(k)$ while $0^2$ and $0^{14}$ are separated at $k = 4$, enumeration of rooted accessible binary tables for $k = 1, 2, 3$ ($1$, $12$, and $216$ canonical representatives, each with free $S_{k-1}$-orbit of size $(k-1)!$), and exact verification of $(L(m)/L(\lceil m/2\rceil)) \mid \binom{m}{\lfloor m/2\rfloor}$ and $L(m) \le 4^{m-1}$ for $1 \le m \le 400$.
\end{enumerate}

\subsection*{Formalization status and scope}
The computational checks use finite transition systems. No machine-checked proof of this paper is claimed. All separation statements concern words in the free monoid $\A^*$, with no implication for equivalence or presentation moves in quotient groups.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}